\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,graphicx,longtable,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\title{Hausdorff dimensions for three uniform approximation exponents}
\author{Daniel Campagnoli}
\date{}
\begin{document}
\maketitle
\begin{center}\small\href{https://github.com/campers/ai-maths/tree/main/papers/product-spectra}{AI-generated mathematics, manuscript and Lean proofs}\end{center}
\par\medskip\noindent\textbf{Abstract.} For an irrational \(\xi\) and \(x\geq 1\), let \(f_\xi(x)\) be the supremum of zero and all \(a>0\) such that every sufficiently large real \(X\) admits a reduced fraction \(p/q\) with \(1\leq q<X\) and \(|\xi-p/q|\leq X^{-a}q^{-1-x}\). Fix a rational \(W>1\) and consider the irrationals of irrationality exponent \(1+W\) satisfying \(f_\xi(x_i)=a_i\) at finitely many rational points \(1\leq x_1<\cdots<x_m<W\) with rational values \(a_i\). If this set is nonempty, its Hausdorff dimension is algebraic, and rational for \(m\leq 2\). For \(m=3\) we exhibit fixed choices of \(W\), the three points and the first two values for which varying the rational value \(a_3\) realises every positive integer as the degree of the dimension over \(\mathbb Q\). In a second family with three prescribed values and \(a_3=36/(N-6)\), the degree is comparable to \(\log N\) for all sufficiently large integers \(N\). The dimension \(d_N\) increases to a rational limit \(D\). For an explicit \(\gamma>0\), the limit points of \(N^\gamma(D-d_N)\) form a closed interval whose endpoints we determine.

\section{1. Uniform approximation and products}

For irrational \(\xi\), let \(\mu(\xi)\) be the supremum of the orders
\(w\) such that \(\left| {\xi - p/q} \right| < q^{- w}\) for arbitrarily
large integers \(q\) and some integer \(p\). For \(x \geq 1\) let
\(f_{\xi}(x)\) be the supremum of zero and all \(a > 0\) for which every
sufficiently large real \(X\) admits a reduced fraction \(p/q\) with
\[1 \leq q < X,\quad\left| {\xi - \frac{p}{q}} \right| \leq X^{- a}q^{- 1 - x}\text{ . }\quad(1)\]
We prescribe \(\mu(\xi) = 1 + W\) with \(1 < W < \infty\) and
\[f_{\xi}\left( x_{i} \right) = a_{i},\quad 1 \leq x_{1} < \ldots < x_{m} < W.\]
Write \(E\) for this set of irrationals. All logarithms are natural.

\par\medskip\noindent\textbf{Theorem 1.} There is a finite test for \(E \neq \varnothing\)
and, for nonempty \(E\), a finite test for \(\dim_{H}E \geq d\). For
nonempty \(E\) and rational \(W,x_{i},a_{i}\), the dimension is
algebraic, and rational if \(m \leq 2\). For \(m = 3\), fix
\[W = \frac{5}{2},\quad\left( x_{1},x_{2},x_{3} \right) = \left( 1,2,\frac{9}{4} \right),\quad\left( a_{1},a_{2} \right) = \left( \frac{1}{2},\frac{1}{30} \right).\]
For each integer \(h \geq 1\) there is a nonempty open interval in which
the positive rational values of \(a_{3}\) giving \(E \neq \varnothing\)
and \(\dim_{H}E\) of degree \(h\) over \(\mathbb{Q}\) are dense.

The change at three comes from the time available after one prescribed
value is reached. Two more requirements can force a long sequence of
denominator increases before the next large approximation. The number of
increases can be arbitrarily large while all three arguments in (1)
remain fixed.

\subsection*{Integer parameters in the product spectrum}

Write \(W_{r}\) for the irrationals of exact exponent \(r\), allowing
\(r = \infty\). For a fixed \(\xi\) and finite \(r \geq 2\), let
\(b_{\xi}(r)\) denote the largest \(s \geq r\) for which \(\xi\) is a
product of elements of \(W_{r}\) and \(W_{s}\). The pointwise product
criterion in {[}2, Theorem 6{]} gives
\[b_{\xi}(r) = r + \frac{r^{2}}{f_{\xi}(r - 1)},\quad\frac{r^{2}}{0} = \infty\text{ . }\quad(2)\]
The maximum is attained. This supplies the link to Schleischitz's
\href{https://arxiv.org/pdf/2002.08228v5\#page=11}{Problem 5 {[}10{]}}
on products. The dimension arguments below use only (1). In Theorem 1
the two fixed values in (2) are \(b_{\xi}(2) = 10\) and
\(b_{\xi}(3) = 273\).

\par\medskip\noindent\textbf{Theorem 2.} Let \(d_{N}\) be the Hausdorff dimension under the
conditions
\[\mu(\xi) = 7,\quad b_{\xi}(4) = 68,\quad b_{\xi}(5) = 2905,\quad b_{\xi}(6) = N.\]
Equivalently \(W = 6\) and
\[f_{\xi}(3) = \frac{1}{4},\quad f_{\xi}(4) = \frac{1}{116},\quad f_{\xi}(5) = \frac{36}{N - 6}.\]
These sets are nonempty for every real \(N \geq 66822\). Their dimension
increases strictly and satisfies
\[D - d_{N} \asymp N^{- \gamma},\quad D = \frac{65455}{308473},\quad\gamma = \frac{\log\rho}{\log\ell},\quad\ell = \frac{414}{95},\quad\rho = \frac{446120}{142623}.\]
For every integer \(N \geq 66822\) the algebraic degree
\(e_{N} = \left\lbrack \mathbb{Q}(d_{N}):\mathbb{Q} \right\rbrack\)
satisfies
\[e_{N} \asymp \log N,\quad\limsup\limits_{N \rightarrow \infty}\frac{e_{N}}{\log N} = \frac{2}{\log\ell}.\]
Under the hypothesis on Dedekind zeta functions in
\href{https://hexagonmath.org/pdf/2612.02311v1\#page=2}{{[}11, Theorem
1.2{]}}, the same quotient tends to \(2/\log\ell\) outside a set of
natural density zero.

The limit points of \(N^{\gamma}\left( D - d_{N} \right)\) form a closed
interval with endpoints approximately \(73.772292\) and \(230.757275\).
Section 9 gives the exact values.

The proof gives \(n = \log N/\log\ell + O(1)\) with \(e_{N} \leq 2n\).
For each \(n = 2^{k}\), \(k \geq 1\), Proposition 10 gives an explicit
progression on which \(e_{N} = 2n\). Equality can fail elsewhere. For
example, \[d_{152772} = \frac{670397}{3323309}.\] Only the density
statement uses the recent uniform irreducibility estimate. We identify
its analytic hypothesis and the separate source for it in §12.

\subsection*{The first two transitions in \(d_{N}\)}

A long interval of slow growth of \(d_{N}\) is followed by a much
shorter interval in which the dimension rises to the next level. The
shorter intervals are coloured in Figure 1. On the first, one additional
denominator increase becomes necessary. Its size varies continuously
until the next long interval begins. The same change occurs at each
subsequent level.

\begin{figure}[htbp]\centering\includegraphics[width=.95\linewidth]{figure.png}\caption{Hausdorff dimension in Theorem 2. The horizontal scale is logarithmic. The line joins 61 values calculated by the comparison in §9.}\end{figure}

\par\medskip\noindent\textbf{Structure of the proof.} At the logarithm of each convergent
denominator we record the best approximation so far, separately for each
exponent. Keeping the records for the smallest argument retains all
later arguments' records as well. A covering count and a
continued-fraction construction give the dimension formula in §3.

The cost of a jump depends on the preceding jumps. For two prescribed
values the cheapest past fixes a single starting cost for the return,
giving the rational formula in §4. For arbitrary finite lists, §§5--6
reduce the test at a proposed dimension to finitely many systems of
inequalities.

In §§7--9 we solve the optimisation for two families of triples. The
length of the return enters the power of a two-by-two matrix. Its two
eigenvalues control both the convergence of the dimension and its
algebraic degree. Sections 10--12 give the arithmetic arguments and the
numerical checks.

\subsection*{Related work}

Bugeaud and Liao \href{https://arxiv.org/pdf/1404.1889v3\#page=3}{{[}1,
Theorem 1.2{]}} prescribed an ordinary and a uniform exponent for
approximation in a fixed base. For continued fractions, Fang, Moreira
and Zhang \href{https://arxiv.org/pdf/2409.00521v1\#page=13}{{[}5,
§1.3.3{]}} studied lower bounds for the maximum of the first \(n\)
digits. In (1) the relevant scale is a denominator, and changing \(x\)
changes which earlier convergent gives the maximum. We count the
surviving intervals directly. The general variational principle of Das,
Fishman, Simmons and Urbański
\href{https://arxiv.org/pdf/1901.06602v13\#page=28}{{[}4, Theorem
4.6{]}} provides a comparison for exponents expressed in terms of
successive minima.

\section{2. Records among the convergents}

Let \(q_{j}\) be the denominators of the regular continued-fraction
convergents of \(\xi\). Omit the initial denominators one. Write
\(u_{j} = \log q_{j}\). Then
\[W = \limsup\limits_{j}\frac{u_{j + 1}}{u_{j}},\quad f_{\xi}(x) = \liminf\limits_{j}\frac{\max(0,\max\limits_{i \leq j}\left( u_{i + 1} - xu_{i} \right))}{u_{j + 1}}\text{ . }\quad(3)\]
Indeed any sufficiently late witness of positive order in (1) is a
convergent by Legendre's criterion. Its error lies between
\(1/\left( 2q_{i}q_{i + 1} \right)\) and
\(1/\left( q_{i}q_{i + 1} \right)\). These bounds give the ordinary
exponent by testing orders above two. In \(q_{j} < X \leq q_{j + 1}\)
the most demanding choice in (1) is \(X = q_{j + 1}\). Taking logarithms
gives the second assertion up to an error at most \(\log 2/u_{j + 1}\).
A finite initial segment contributes only \(o(1)\).

At \(x = 1\), \(1 + f_{\xi}(1)\) is the weak uniform exponent of German
\href{https://arxiv.org/pdf/2507.03554\#page=2}{{[}6, Definition 2{]}}.
The endpoint convention on \(q\) is immaterial by replacing \(X\) by
\(X/2\) at an arbitrarily small loss of positive order. Compare
Moshchevitin \href{https://arxiv.org/pdf/2603.25071v1\#page=2}{{[}7,
(7)--(9){]}} for the corresponding convergent formula and
\href{https://arxiv.org/pdf/2603.25071v1\#page=4}{(16)} for the upper
bound.

\subsection*{Restrictions on the prescribed values}

Put \(M_{i} = 1 - x_{i}/W\). An admissible list necessarily satisfies
\[0 \leq a_{i} \leq M_{i},\quad\frac{a_{j}}{M_{j}} \leq \frac{a_{i}}{M_{i}},\quad\frac{1 - a_{j}}{x_{j}} \leq \frac{1 - a_{i}}{x_{i}}\quad(i < j)\text{ . }\quad(4)\]
For the cap, a late step of ratio \(T = u_{k + 1}/u_{k} \leq W + o(1)\)
gives a score \(u_{k + 1} - x_{i}u_{k}\) at most
\(\left( M_{i} + o(1) \right)u_{k + 1}\). Moreover
\[\frac{\left( T - x_{j} \right)_{+}}{M_{j}} \leq \frac{\left( T - x_{i} \right)_{+}}{M_{i}} + o(1).\]
Take maxima and lower limits in (3). For the final inequality, a step
attaining the maximum at \(x_{i}\) at time \(U = u_{k + 1}\) has start
at most \(\left( 1 - a_{i} + o(1) \right)U/x_{i}\) since its end is at
most \(U\). At \(x_{j}\) the same step loses at most
\(\left( x_{j} - x_{i} \right)\) times this start. This gives (4) if
\(a_{i} > 0\). If \(a_{i} = 0\) the inequality is automatic.

The inequalities suffice for two prescribed values. Section 6 will give
a line along which all pairs pass but the triple fails on infinitely
many intervals.

\subsection*{Nesting of strict record sequences}

A strict record at \(x\) is a step
\(\left\lbrack u_{j},u_{j + 1} \right\rbrack\) whose score
\(u_{j + 1} - xu_{j}\) exceeds zero and all earlier scores. Every strict
record at \(x_{i}\) is a strict record at \(x_{1}\). Decreasing the
argument gives the largest gain to the line with the latest start. We
may therefore retain just the records at \(x_{1}\) in all running
maxima. When \(a_{1} > 0\) these records are infinite in number. Between
them the maxima are constant. The smallest normalised maximum in such a
gap occurs just before the next record.

\section{3. A formula for the Hausdorff dimension}

Suppose \(a = a_{1} > 0\) and put \(x = x_{1}\). Use sequences
\[1 < T_{j} \leq L_{j},\quad\inf\limits_{j}T_{j} > 1,\quad\limsup\limits_{j}T_{j} = W.\]
A step starts at logarithmic time \(A_{j}\), jumps to
\(B_{j} = T_{j}A_{j}\) and next starts at \(A_{j + 1} = L_{j}A_{j}\).
Set \(S_{1} = F_{i,1} = 0\) and
\[S_{j + 1} = \frac{S_{j} + T_{j} - 1}{L_{j}},\quad F_{i,j + 1} = \frac{\max(F_{i,j},T_{j} - x_{i})}{L_{j}},\quad d_{j} = \frac{2 - S_{j}}{1 + T_{j}}\text{ . }\quad(5)\]
Thus \(S_{j} = J_{j}/A_{j}\) with
\(J_{j} = \sum_{k < j}\left( B_{k} - A_{k} \right)\) the accumulated
length of the jumps. We call \(S_{j}\) the cost at this start. The
\(F_{i,j}\) are the normalised maxima before the jump.

\par\medskip\noindent\textbf{Lemma 3.} The set \(E\) is nonempty precisely when such a
sequence exists with \(\liminf\limits_{j}F_{i,j} = a_{i}\) for all
\(i\). In that case \[\dim_{H}E = \sup\liminf\limits_{j}d_{j},\quad(6)\]
over these sequences. For the upper bound it suffices to take the
records of points in \(E\).

\par\medskip\noindent\textbf{Proof.} Use the strict records at \(x\) from §2. A finite
initial segment has no effect on (5) in the limit. The current score
supplies the next floor, so
\[B_{j} - xA_{j} \geq \left( a - o(1) \right)A_{j + 1},\quad T_{j} \geq \lambda - o(1),\quad\lambda = \frac{x}{1 - a} > 1\text{ . }\quad(7)\]
Steps of ratio tending to \(W\) eventually set records. Their scores
divided by the start tend to \(W - x > M_{1}\), whereas the earlier
scores in these units are at most \(M_{1} + o(1)\). Hence the retained
ratios have upper limit \(W\). Formula (3) gives the required lower
limits in (5).

Work in a bounded real interval. Put the endpoints through step \(j\)
into bins of unit length. The first rational centre has
\(O\left( e^{2A_{1}} \right)\) possibilities. At stage \(k\) a centre
confines the target to an interval of length
\(O\left( e^{- A_{k} - B_{k}} \right)\). The next centres are within a
comparable distance and are separated by \(\gg e^{- 2A_{k + 1}}\). Since
\(A_{k + 1} \geq B_{k}\), each centre permits at most
\[O\left( e^{2A_{k + 1} - A_{k} - B_{k}} \right)\] successors. Unit bins
affect only the constant.

Thus one history through step \(j\) costs at most
\[\exp(2A_{j} - J_{j} + O(j))\text{  intervals of length  }O\left( e^{- A_{j} - B_{j}} \right)\text{ . }\quad(8)\]
Fix bounds on the first start and on all ratios \(T_{j}\) and a common
lower bound above one for them, taking countable unions afterwards. With
\(A_{j} \in \lbrack R,R + 1)\) there are \(O\left( \log R \right)\)
steps and \(\exp(O\left( \log^{2}R \right))\) histories. Every point has
arbitrarily late indices with \(d_{j}\) less than any strict upper bound
for the right side of (6) restricted to actual records. In any still
larger dimension the sum of the resulting cover costs over integral
\(R\) converges exponentially. This proves the upper bound.

\subsection*{Realising a prescribed sequence}

We construct a compact subset of \(E\) from any sequence in the lemma.
Start in a continued-fraction cylinder inside any chosen open interval,
with first log denominator \(A_{1}\) large. Follow the planned
logarithms \(A_{j},B_{j}\) using the following two kinds of choices.

\par\medskip\noindent\textbf{At a jump.} Use any next digit in
\[\lbrack e^{B_{j} - A_{j}},2e^{B_{j} - A_{j}}).\] The log denominator
and log number of choices both increase by \(B_{j} - A_{j} + O(1)\).

\par\medskip\noindent\textbf{Between jumps.} Starting at planned time \(p\) in the gap
\(\left\lbrack B_{j},A_{j + 1} \right\rbrack\), use a block of log
length \(t = \sqrt{p}\) whenever it fits. Take all canonical finite
continued fractions in \((0,1)\) with denominator in \(\lbrack Q,2Q)\),
\(Q = \left\lceil e^{t} \right\rceil\), and last digit at least two.
Advance \(p\) by \(t\) and repeat. Omit the last unused piece of length
less than \(\sqrt{p}\).

There are \(\asymp Q^{2}\) choices. For a lower bound pair denominators
with numerators below \(Q\). Removing pairs having a common divisor at
least two costs at most
\[Q^{2}\sum_{d \geq 2}d^{- 2} + O\left( Q\log Q \right),\] and the
series is less than one. The words are prefix-free because extending a
word by a nonempty suffix ending in a digit at least two at least
doubles the denominator. Concatenation multiplies denominators up to a
factor two by the continuant identity. The increments of log denominator
and log count are therefore \(t + O(1)\) and \(2t + O(1)\) respectively.

\subsection*{Control of the rounding errors}

At each planned boundary \(p\) the error in the actual log denominator
is \(O\left( \sqrt{p} \right)\). Each full block increases the square
root of planned time by an amount bounded below, so there are
\(O\left( \sqrt{p} \right)\) blocks up to that time. The omitted
remainders sum to \(O\left( \sqrt{p} \right)\) since successive starts
grow geometrically. These estimates also apply to the accumulated error
in the logarithm of the number of choices.

Every digit within a gap has ratio \(1 + o(1)\) on the logarithmic
scale. Its positive contribution to any normalised maximum is \(o(1)\)
since \(x_{i} \geq 1\). The prescribed jumps have bounded ratios, so
their actual ratios have upper limit \(W\). At each new start the maxima
obey the recurrence (5) with an additive error tending to zero. Since
\(\inf\limits_{j}L_{j} > 1\), the propagated error tends to zero.
Formula (3) places every infinite branch in \(E\).

\subsection*{Mass at intermediate scales}

Give equal conditional mass to all choices. Cylinders at planned scale
\(p\) have disjoint interiors and lengths
\(\exp( - 2p + O\left( \sqrt{p} \right))\) by the length formula
\(1/\left( q\left( q + q_{\text{prev}} \right) \right)\). At
\(A = A_{j}\) the negative log mass of each cylinder is
\[U = 2A - J_{j} + O\left( \sqrt{A} \right).\] At \(B = B_{j}\) it is
\(U + B - A + O\left( \sqrt{B} \right)\). An interval of length
\(e^{- y}\) meets at most
\(O\left( 1 + \exp(2p - y + O\left( \sqrt{p} \right)) \right)\)\allowbreak
cylinders at scale \(p\). For \(2A \leq y \leq 2B\) use the better
estimate from the two levels. The negative log mass of the interval is
at least \[2A - J_{j} + \max(0,y - A - B) - O\left( \sqrt{A} \right).\]
After division by \(y\) this is smallest, up to \(o(1)\), at \(A + B\),
giving \(d_{j} - o(1)\). For \(2B \leq y \leq 2A_{j + 1}\) use a
boundary within \(O\left( \sqrt{y} \right)\) of \(y/2\) to get the bound
\(y - J_{j + 1} - O\left( \sqrt{y} \right)\). Here the smallest ratio is
at \(2B\) up to \(o(1)\). The mass distribution principle proves the
reverse inequality in (6). \hfill\(\square\)

\par\medskip\noindent\textbf{Zero values.} If \(a_{1} = 0\), (4) forces all values to vanish.
Take \(T_{j} = W\), \(L_{j} = W + j^{2}\) in the construction. Then
\(S_{j}\) and all \(F_{i,j}\) tend to zero, giving dimension at least
\(2/(1 + W)\). For the upper bound use the \(O(q)\) rationals of each
denominator \(q\) on a bounded interval and radii \(q^{- v}\) for
\(v < 1 + W\). Their tails give dimension at most \(2/v\). Let \(v\)
increase to \(1 + W\).

\subsection*{Accumulated length at successive records}

For later use, at the strict records in (7),
\[S_{j + 1} \geq \frac{a\left( S_{j} + T_{j} - 1 \right)}{T_{j} - x} - o(1) \geq \frac{a\left( S_{j} + W - 1 \right)}{W - x} - o(1)\text{ . }\quad(9)\]
The quotient decreases with \(T_{j}\) and \(T_{j} - x\) stays away from
zero. The last affine map has slope at most \(1/W < 1\). Thus
\(\liminf S_{j} \geq h_{\ast} \mathrel{:=} a(W - 1)/(W - x - a)\). Since some
ratios tend to \(W\), (6) gives
\[\dim_{H}E\leq \frac{\left( 2 - h_{\ast} \right)}{1 + W}.\] For a
single prescribed value this is an equality. Take \(T_{j} = W\),
\(L_{j} = (W - x)/a\) throughout. The cost tends to \(h_{\ast}\) and the
normalised maximum tends to \(a\).

\section{4. Two prescribed values}

Take \(1 \leq x < y < W\), \(a = f_{\xi}(x) > 0\), \(b = f_{\xi}(y)\)
satisfying (4). Put \(\lambda = x/(1 - a)\) and for \(T > x + a\) define
\[h(T) = \frac{a(T - 1)}{T - x - a},\quad D_{0}(T) = \frac{2 - h(T)}{1 + T},\quad t = x + \frac{a(y - x)}{a - b}.\]
Then \(\max(\lambda,y) \leq t \leq W\) by (4), and \(\lambda > x + a\).
Put
\[c_{0} = 1,\quad c_{j + 1} = \max(\frac{ac_{j}}{W - x},\frac{ac_{j} - b}{y - x}),\quad G = a + (x - 1 + a)\sum_{j \geq 1}c_{j}.\]
The ratios \(c_{j + 1}/c_{j}\) are nonincreasing. They start at
\(a/(t - x) \leq 1/\lambda\) and stay above or equal to \(a/(W - x)\).
Indeed after division by \(c_{j}\) the second term decreases as
\(c_{j}\) decreases. The ratios are eventually constant, from the start
if \(b = 0\). Comparison with the two geometric sums gives
\(h(W) \leq G \leq h(t)\). Since \(h\) decreases strictly there is a
unique \(\tau \in \lbrack t,W\rbrack\) with \(h(\tau) = G\).

\par\medskip\noindent\textbf{Proposition 4.} The pair occurs, and its Hausdorff dimension is
\[\min(D_{0}(W),D_{0}(\tau))\text{ . }\quad(10)\] For rational data all
quantities in (10) are rational.

\par\medskip\noindent\textbf{Upper bound.} The bound \(D_{0}(W)\) follows from (9). Visit
record starts \(A_{i}\) where the normalised maximum at \(y\) tends to
\(b\). For any fixed \(j \geq 1\), (7) and the cap at the visit give
\[\left( a - o(1) \right)A_{i - j + 1} \leq B_{i - j} - xA_{i - j} \leq \min(\left( W - x + o(1) \right)A_{i - j},\left( b + o(1) \right)A_{i} + (y - x)A_{i - j}).\]
Induction gives \(A_{i - j}/A_{i} \geq c_{j} - o(1)\). The length of
this earlier jump is at least
\((x - 1)A_{i - j} + \left( a - o(1) \right)A_{i - j + 1}\). Sum over
any fixed number of earlier jumps, pass to the limit, then let their
number tend to infinity. This yields \(S_{i} \geq G - o(1)\) along the
visits.

For \(D_{0}(\tau) < D_{0}(W)\) assume a lower limit of the \(d_{j}\) in
(5) strictly greater than \(D_{0}(\tau)\). Fix \(d'\) strictly between
the two. At all sufficiently late starts
\(S_{j} \leq 2 - d'\left( 1 + T_{j} \right)\). Whenever
\(S_{j} \geq G - \varepsilon\) this forces \(T_{j} < \tau\) for small
fixed \(\varepsilon > 0\).

The function \(2 - h(T) - D_{0}(\tau)(1 + T)\) is strictly concave for
\(T > x + a\), vanishes at \(\tau\) and is positive at \(W\). Thus for
\(T_{j} < \tau\) in this domain,
\[h\left( T_{j} \right) - S_{j} \geq \left( d' - D_{0}(\tau) \right)\left( 1 + T_{j} \right).\]
By (7) the ratios eventually stay away from \(x + a\). The first
inequality in (9) reads
\[S_{j + 1} \geq S_{j} + \left( 1 - \frac{a}{T_{j} - x} \right)\left( h\left( T_{j} \right) - S_{j} \right) - o(1).\]
The coefficient of the difference stays positive and bounded away from
zero. Starting at a late visit this gives a fixed increase at every
subsequent step, contradicting \(S_{j} \leq 1\).

\subsection*{The optimal two-value recurrence}

Take \(L = (T - x)/a\) with \(t \leq T \leq W\). The latest step
supplies exactly \(a\) at \(x\) and at least \(b\) at \(y\) at the next
start. The cost obeys the affine contraction
\[S \mapsto \frac{a(S + T - 1)}{T - x},\] whose fixed point is \(h(T)\).
Use longer and longer runs at \(W\), bringing \(S\) to \(h(W) + o(1)\).

Suppose \(b > 0\). After each run take the ratios
\[T_{j}^{\ast} = x + a\frac{c_{j - 1}}{c_{j}}\] in decreasing order of
the indices \(j \geq 1\), omitting the constant tail with value \(W\).
Thus the ratios descend to \(t\). When \(t = W\) this list is empty.
Scale the final start to one. The preceding starts are
\(c_{1},c_{2},..\text{ .}\) through the long run, since the total
multipliers are \(c_{j - 1}/c_{j}\). The scores there at \(y\) in the
units of the final start are \[ac_{j - 1} - (y - x)c_{j} \leq b.\] The
latest score is \(b\) and older contributions before the run tend to
zero. The cost at this visit is \(G + o(1)\) by summing the lengths. If
\(b = 0\) take a growing run of \(t = y\) instead. The normalised
maximum at \(y\) decays to zero and the cost tends to \(h(t) = G\).

From the visit return to \(W\) by taking \(T\) from \(\tau\) up to \(W\)
in steps of size tending to zero. The cost follows \(h(T)\) with
vanishing error, starting at \(G = h(\tau)\). Indeed one step contracts
the error by at most \(1/\lambda\), plus the change in \(h\) between
adjacent ratios.

On descent the fixed points increase, so each incoming cost is at most
\(h(T) + o(1)\). It is also at most \(G + o(1)\) since the costs
increase to the visiting cost up to vanishing error. For \(T \leq \tau\)
the latter gives rate at least \(D_{0}(\tau) - o(1)\). For
\(T \in \lbrack\tau,W\rbrack\) on either part, concavity of
\(2 - h(T) - d(1 + T)\) with \(d\) given by (10) and the two endpoint
tests suffice. Repeat with increasing accuracy and use Lemma 3. This
proves (10). \hfill\(\square\)

\par\medskip\noindent\textbf{Example.} At \(W = 4\) take \((x,a) = (2,3/7)\) and
\((y,b) = (3,1/6)\). Then \(c_{1} = 11/42\) and all subsequent ratios
are \(3/14\). Hence \(G = 19/21\), \(\tau = 26/7\) and the dimension is
\(23/99\). The individual requirements give dimensions \(13/55\) and
\(7/25\). Thus the joint dimension is strictly smaller than both.

\section{5. A finite criterion for prescribed exponents}

Assume (4) and \(a = a_{1} > 0\). As before \(x = x_{1}\),
\(\lambda = x/(1 - a)\). For each positive requirement put
\[c_{i} = \frac{a_{i}}{M_{i}},\quad\lambda_{i} = \frac{x_{i}}{1 - a_{i}},\quad L_{i}(T) = \frac{T - x_{i}}{a_{i}},\quad h_{i}(T) = \frac{T - 1}{L_{i}(T) - 1},\]
defining \(h_{i}\) for \(T > x_{i} + a_{i}\) and optimising over
\(T \geq \lambda_{i}\). Over these indices put
\[\Lambda = \max\limits_{i}\lambda_{i},\quad c_{\ast} = \min\limits_{i}c_{i},\quad L(T) = \min\limits_{i}L_{i}(T),\quad H(T) = \max\limits_{i}h_{i}(T).\]
By (4), \(L(T) \geq T\) for \(T \geq \Lambda\) and
\(H(W) = h_{1}(W) = h_{\ast}\). Let \(z\) be the first argument with a
zero value, or \(W\) if there is none. Then \(\Lambda \leq z \leq W\).

\par\medskip\noindent\textbf{Proposition 5.} For \(d \geq 0\), the set \(E\) is nonempty with
\(\dim_{H}E \geq d\) if and only if both tests below pass.

\par\medskip\noindent\textbf{Endpoint inequalities.} Require
\[2 - H(T) \geq d(1 + T)\quad(T = z,W)\text{ . }\quad(11)\] Let \(\tau\)
be the smallest \(T \in \lbrack\Lambda,W\rbrack\) satisfying the
inequality and set \(K = 2 - d(1 + \tau)\). The full allowed interval is
\(\lbrack\tau,W\rbrack\) by concavity of each
\(2 - h_{i}(T) - d(1 + T)\).

\par\medskip\noindent\textbf{Jump constraints at each prescribed minimum.} For each \(j\)
with \(a_{j} > 0\), separately, take a time \(0 < r \leq c_{j}\). Set
all heights \(V_{i} = rM_{i}\) and accumulated length
\(J = \left( h_{\ast} + W - 1 \right)r/W\). Find disjoint ordered jumps
\(\lbrack p,b\rbrack\), allowing shared endpoints, inside
\(\lbrack r,1\rbrack\) followed by others inside \(\lbrack 1,Q\rbrack\)
for \(1 \leq Q \leq 1/c_{\ast}\). At each jump require
\[\lambda p \leq b \leq Wp,\quad V_{i} \geq a_{i}p\quad(1 \leq i \leq m),\quad J + d(p + b) \leq 2p.\]
Then set \(V_{i} \leftarrow \max(V_{i},b - x_{i}p)\) and
\(J \leftarrow J + b - p\). At time one, after jumps ending there and
before any starting there, require \(V_{i} \geq a_{i}\) and
\(V_{j} = a_{j}\). At \(Q\) require \(V_{i} \geq a_{i}Q\) and
\(J \leq KQ\).

If the list before the visit is nonempty, impose the additional
condition that its first jump ends at \(b \geq c_{j}\). Thus the two
jump counts are bounded respectively by
\[1 + \left\lfloor \frac{\log(1/c_{j})}{\log\lambda} \right\rfloor,\quad\left\lfloor \frac{\log(1/c_{\ast})}{\log\lambda} \right\rfloor.\]
Either list may be empty. At \(d = 0\) the first test and all cost
conditions are automatic. One can then end at \(Q = 1\).

\subsection*{Bound on the number of subsequent jumps}

\par\medskip\noindent\textbf{Proof of necessity.} Take actual strict records of lower rate at
least \(d\). This suffices initially for \(d < \dim_{H}E\) by Lemma 3,
and for \(d = 0\) whenever \(E\) is nonempty. For the first test use the
one-value upper bound separately at every positive argument. If there is
a zero argument \(z\), use also (10) for each pair \(x_{i},z\). At a
zero second value the return ratio in (10) is exactly \(z\).

We need a start with cost at most \(K + o(1)\) at or soon after a
required visit. For \(K \geq 1\) any start suffices. Otherwise
\(H(\Lambda) = 1\) gives \(\tau > \Lambda\). There is a positive index
\(k\) with \(h_{k}(\tau) = K\) and
\[2 - h_{k}(T) < d(1 + T)\quad\left( \lambda_{k} \leq T < \tau \right).\]
Indeed some left endpoint is \(\tau\). At every sufficiently late strict
record for \(x_{k}\), the cost at its start satisfies
\[S \leq K + o(1)\text{ . }\quad(12)\] To prove this, take its ratio
\(T\). The next such record starts at relative time at most
\(\left( T - x_{k} \right)/\left( a_{k} - o(1) \right)\), since the
current score must last that long. Any intervening jumps only add
length. Consequently
\[S_{\text{next }} \geq S + \left( 1 - \frac{a_{k}}{T - x_{k}} \right)\left( h_{k}(T) - S \right) - o(1).\]
Here \(T \geq \lambda_{k} - o(1)\) and \(\lambda_{k} > x_{k} + a_{k}\).
If \(S \geq K + \delta\) for fixed \(\delta > 0\), the rate bound forces
\(T \leq \tau - \delta/(2d)\) eventually. On this compact range
\(h_{k}(T) - S\) stays uniformly positive since
\(S \leq 2 - d(1 + T) + o(1)\). At each successive \(x_{k}\) record the
cost increases by a fixed positive amount. This is impossible and proves
(12).

Now take starts tending to the prescribed minimum at \(x_{j}\) and scale
each to one. End there if \(K \geq 1\). Otherwise stop at the first
\(x_{k}\) record starting at or after one. Its start is at most
\(M_{k}/a_{k} + o(1) = 1/c_{k} + o(1)\) because the previous height at
one is at most \(M_{k} + o(1)\) and must last until this start. This
gives the bound on \(Q\).

Retain the first-argument records before time one with endpoint at least
\(c_{j}\) and all records from one up to the stopping start. Their
number stays bounded by (7). Pass to a subsequence with fixed counts and
convergent times, heights and costs. The limiting jumps satisfy the
order and ratio bounds above.

\subsection*{Truncation of the initial record sequence}

Write \(p\) for the first retained start before time one, or one if
there is none. Let \(V_{i}^{0}\) be the limiting heights from the
discarded prefix. Set \(r = V_{1}^{0}/M_{1}\). Then
\[0 < r \leq \min(p,c_{j}).\] Indeed a discarded score comes from an
endpoint at most \(\min(p,c_{j})\), and \(V_{1}^{0} \geq ap\) with
\(p \geq c_{j}/W\). The line comparison of §2 gives
\(V_{i}^{0} \leq rM_{i}\). Replacing the prefix by these larger heights
preserves every floor. The height at the visit cannot rise above
\(a_{j}\) at \(x_{j}\) since \(r \leq c_{j}\).

This replacement also respects the bound on \(J\). A discarded record
giving \(V_{1}^{0}\) has limiting start \(v > 0\), ratio \(T \leq W\)
and incoming cost at least \(h_{\ast}\) by (9). Thus
\[J_{\text{old }} \geq \left( h_{\ast} + T - 1 \right)v \geq \frac{h_{\ast} + W - 1}{W - x}V_{1}^{0} = \left( h_{\ast} + W - 1 \right)\frac{r}{W}.\]
The middle inequality follows by decreasing the quotient
\(\left( h_{\ast} + T - 1 \right)/(T - x)\) to its value at \(W\). No
later cost increases. This proves the second test.

For equality take \(d\) up to the dimension. Counts stay bounded
uniformly and \(r\) stays positive, since
\(r \geq ac_{j}/\left( WM_{1} \right)\). All inequalities are closed
with bounded variables. A limit of the chosen \(\tau\) is admissible at
equality. Using the least admissible \(\tau\) can only increase \(K\).

\subsection*{Concatenation of finite jump sequences}

\par\medskip\noindent\textbf{Proof of sufficiency.} At \(T \in \lbrack\tau,W\rbrack\) a step
with total ratio \(L(T)\) supplies every positive floor. Its cost map is
\(S \mapsto (S + T - 1)/L(T)\) with fixed point \(H(T)\). Start with a
long run at \(W\) and \(L(W) = (W - x)/a\). The cost tends to
\(h_{\ast}\).

Rescale a successful history so that \(r/W\) is the next start. The jump
from \(r/W\) to \(r\) gives heights \(rM_{i}\) because earlier scores
contribute at most \(rM_{i}/W\). The accumulated length at \(r\) in
these units is \(\left( h_{\ast} + W - 1 \right)r/W + o(1)\). The
initial jump has rate \(\left( 2 - h_{\ast} \right)/(1 + W) + o(1)\).
Follow the chosen jumps. Heights are constant in each gap, so testing
its right endpoint suffices. A positive height exactly at its floor at
one cannot last through any further wait, so the continuation either
starts there or is empty. All rates are at least \(d - o(1)\) and the
cost at the end is at most \(K + o(1)\).

Repeat the step at \(\tau\). Since \(H(\tau) \leq K\), this preserves
the bound on cost and approaches \(H(\tau)\). Increase the ratio slowly
from \(\tau\) to \(W\) with total multiplier \(L(T)\). The cost tracks
\(H(T)\) as in §4, since the contractions are uniform. All these steps
satisfy the rate bound up to a vanishing error by the first test.

For zero values make a separate trip from a long run at \(W\) to a long
run at \(z\), then slowly back to \(W\). The starting cost
\(h_{\ast} + o(1)\) is at most \(H(z) + o(1)\) and the maxima at the
zero arguments decay geometrically during the run at \(z\). Cycle
through these trips and all positive requirements with increasing
accuracy. The sequence has upper ratio limit \(W\), every normalised
maximum has the right lower limit and the lower limit of the rates is at
least \(d\). Lemma 3 completes the proof of Proposition 5. \hfill\(\square\)

\subsection*{Quantifier elimination and algebraicity}

At fixed input the numbers of variables and inequalities have a finite
bound. For rational data one can obtain the jump bounds simply by
multiplying by \(\lambda\) until the relevant product exceeds one. Each
maximum in a history can be evaluated by splitting into its finitely
many choices.

For variable \(d\) we may use any admissible \(\tau \leq z\), since the
least one makes the last cost test easiest. Clearing positive
denominators gives polynomial inequalities. Thus the set of admissible
\(d \geq 0\) is semialgebraic over the rationals for rational prescribed
data, by elimination of real quantifiers. Its upper endpoint is a real
algebraic number. This proves the first assertions of Theorem 1.

For a proposed rational \(d > 0\) one can even use rational linear
programming. Check (11), then divide every time, height and length by
\(Q\). Now the final time is one and the visit time is variable in
\(\left\lbrack c_{\ast},1 \right\rbrack\). In each linear branch
minimise the final cost \(S\) before imposing \(S \leq K\). The feasible
region is compact, by the lower bound on \(r\) in the proof and the
bounds on all the times. Set \[T_{0} = \min(W,\frac{2 - S}{d} - 1).\]
Then \(S \leq K\) means precisely \(T_{0} \geq \Lambda\) and
\(2 - H\left( T_{0} \right) \geq d\left( 1 + T_{0} \right)\). In fact
these tests say \(T_{0} \geq \tau\). Thus the comparison includes
equality without computing any irrational left endpoint. The number of
branches can be large.

\section{6. Infinitely many gaps in a section of the spectrum}

The bound on the length of a history in §5 depends on the prescribed
values. This dependence is necessary even at three fixed arguments.

\par\medskip\noindent\textbf{Proposition 6.} At \(W = 6\) take
\[f_{\xi}(1) = \frac{2}{3},\quad f_{\xi}(3) = \frac{1}{2t},\quad f_{\xi}(4) = \frac{1}{3t},\quad t > 0.\]
Every pair occurs for \(t \geq 5/4\). The triple occurs exactly for
\[t \in \left\{ \frac{5}{4} \right\} \cup \bigcup_{k \geq 1}\left\lbrack 3^{k},\frac{13 \cdot 3^{k} - 3}{8} \right\rbrack\text{ . }\quad(13)\]
In particular the set of triples of possible values is not
semialgebraic.

\par\medskip\noindent\textbf{Proof.} The three largest exponents in (2) are
\(8,4 + 32t,5 + 75t\). Put \(c = 1/t\). Condition (4) is equivalent to
\(c \leq 4/5\) and Proposition 4 settles each pair. Apply Proposition 5
with \(d = 0\) to the visit at the middle argument. A jump
\(\lbrack p,B\rbrack\) supplying the last value must satisfy
\[B - 3p \leq \frac{c}{2},\quad B - 4p \geq \frac{c}{3},\quad B \leq 6p.\]
Thus \(p = c/6\) and \(B = c\). This jump dominates every earlier score,
so the history may start with it. If the initial jump already supplies
the last value it too ends at \(c\). The two larger arguments are now
supplied until time one.

The first requirement allows the next start or terminal time anywhere in
\(\lbrack c,5c/4\rbrack\). Every subsequent jump obeys
\(3p \leq B \leq 3p + c/2\). Discard jumps that fail to improve the
first score. From \(p\) the next start \(s\) must satisfy
\[B \leq s\leq \frac{(B - p)}{2/3},\quad\text{ hence }\quad 3p \leq s \leq 3p + 3\frac{c}{4}.\]
Conversely any such \(s\) works with \(B = p + 2s/3\). This gives
\(B \leq 6p\) since \(p \geq c\), and \(B - 4p \leq c/3\). The latest
score suffices even if an earlier one is as large. Thus a start interval
\(\lbrack l,h\rbrack\) advances to \(\lbrack 3l,3h + 3c/4\rbrack\).
After \(k\) jumps the interval is
\[\left\lbrack c \cdot 3^{k},c\left( 13 \cdot 3^{k} - 3 \right)/8 \right\rbrack.\]
It must contain one. All intermediate times are then automatically at
most one. The same history visits both larger arguments. For the first
argument an initial jump ending at \(4/5\) suffices. This proves (13).
Parametrising by \(c\) gives an affine line with infinitely many
separated intervals, impossible for a semialgebraic set. \hfill\(\square\)

Rivard-Cooke and Roy
\href{https://arxiv.org/pdf/1912.06483v1\#page=12}{{[}9, Theorem 5.1{]}}
give an earlier nonsemialgebraic spectrum in parametric geometry of
numbers. Their section has infinitely many isolated points. Formula (13)
gives whole intervals in the present one-variable approximation problem.

\section{7. Optimal jump sequences for three prescribed values}

We now specialise to two families, denoted by I and II. In both write
\(x < y < z < W\) for the three arguments and \(a,b,c\) for the
corresponding values of \(f_{\xi}\). Only \(c\) varies. We have
\(y = x + 1 = x/(1 - a)\). Put
\[L_{x}(T) = \frac{T - x}{a},\quad h_{x}(T) = \frac{T - 1}{L_{x}(T) - 1}\]
and use the same notation for \(y,z\). Define \(g = b(W - z)/(W - y)\).

{\small 
\begin{longtable}[]{@{}llllllll@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Family & \(W\) & \(x\) & \(y\) & \(z\) & \(a\) & \(b\) & \(g\) \\
I & \(5/2\) & 1 & 2 & \(9/4\) & \(1/2\) & \(1/30\) & \(1/60\) \\
II & 6 & 3 & 4 & 5 & \(1/4\) & \(1/116\) & \(1/232\) \\
\end{longtable}
}

\subsection*{The least cost at the second minimum}

Take long runs of the pair of ratios \(\left( W,L_{x}(W) \right)\), then
the two indicated steps \(\left( T,L_{x}(T) \right)\). Write \(\sigma\)
for the limiting cost at the start after the last step.

{\small 
\begin{longtable}[]{@{}llllll@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Family & Repeat & Step 1 & Step 2 & \(h_{\ast}\) & \(\sigma\) \\
I & \((5/2,3)\) & \((13/6,7/3)\) & \((29/14,15/7)\) & \(3/4\) &
\(53/60\) \\
II & \((6,12)\) & \((25/6,14/3)\) & \((113/28,29/7)\) & \(5/11\) &
\(587/638\) \\
\end{longtable}
}

At \(x\) the normalised maximum is \(a\) throughout in the limit. At
\(y\) it descends from \(1/6\) through \(1/14\) to \(1/30\) in I, and
from \(1/6\) through \(1/28\) to \(1/116\) in II. At \(z\) it decays to
\(g\). Substitution in (5) gives costs after step one of \(23/28\) and
\(239/308\). The two descent rates are \(15/38,33/86\) in I and
\(102/341,377/1551\) in II. Both exceed the corresponding repeated rate
\(\left( 2 - h_{\ast} \right)/(1 + W)\).

Conversely take a limiting visit to the minimum \(b\) at \(y\) along
actual first-argument record starts. Scale the visiting time to one. The
normalised maximum at \(z\) is at most \(g\) by the line comparison in
§2. Write \(p\) and \(q'\) for the starts of the last and penultimate
records. By (7) their scores at \(x\) are at least \(a\) and \(ap\) in
the limit. Their scores at \(y\) are at most \(b\). Hence
\(p \geq a - b\) and \(q' \geq ap - b\). By (9) the visiting cost
satisfies
\[S \geq a + (x - 1 + a)p + \left( x - 1 + h_{\ast} \right)q' \geq \sigma.\]
The last inequality follows by inserting \((p,q') = (7/15,1/5)\) in I
and \((7/29,3/58)\) in II. Thus the two displayed steps simultaneously
minimise the cost and maximise the height available at \(z\).

\subsection*{Recurrence for the cost \(s_{j}\)}

Use a proposed rate \(d > 0\) with \((1 + x)d < 1\). From
\(s_{0} = \sigma\) define
\[t_{j} = \frac{2 - s_{j}}{d} - 1,\quad\ell_{j} = \frac{t_{j} - x}{a},\quad s_{j + 1} = a + \frac{s_{j} + x - 1}{\ell_{j}} = \Phi_{d}\left( s_{j} \right),\]
\[\Phi_{d}(s) = \frac{a(1 - d)(2 - s)}{2 - s - (1 + x)d},\quad P_{n} = \prod_{j = 0}^{n - 1}\ell_{j}\text{ . }\quad(14)\]
Here \(t_{j}\) is the largest ratio compatible with rate \(d\) at cost
\(s_{j}\). The cost then drops to its smallest allowed value by waiting
until the first requirement forces another jump. More precisely,
consecutive limiting costs \(w_{i},w_{i + 1}\) on a passage of lower
rate at least \(d\), with jump and total ratios \(T_{i},L_{i}\), satisfy
\[L_{i}\leq \frac{\left( T_{i} - x \right)}{a},\quad T_{i}\leq \frac{\left( 2 - w_{i} \right)}{d} - 1,\quad w_{i + 1} \geq a + \frac{w_{i} + x - 1}{L_{i}} \geq \Phi_{d}\left( w_{i} \right)\text{ . }\quad(15)\]
The limiting costs \(w_{i}\) lie in
\(\left\lbrack h_{\ast},1 \right\rbrack\) by (9), with \(h_{\ast} > a\).
The recursion (14) need not respect the upper bound \(t_{j} \leq W\). If
the lower rate exceeds \(d\) the second and last comparisons are strict.

Let \(u\) solve \(h_{x}(u) = \sigma\), write \(\ell = L_{x}(u)\), and
set
\[D = \frac{2 - \sigma}{1 + u},\quad d_{-} = \frac{2 - \sigma}{1 + z}.\]
The constants in II coincide with those in Theorem 2.

{\small 
\begin{longtable}[]{@{}lllll@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Family & \(u\) & \(\ell\) & \(D\) &
\(\left( 2 - h_{\ast} \right)/(1 + W)\) \\
I & \(99/46\) & \(53/23\) & \(1541/4350\) & \(5/14\) \\
II & \(777/190\) & \(414/95\) & \(65455/308473\) & \(17/77\) \\
\end{longtable}
}

For \(d \in \left\lbrack d_{-},D \right\rbrack\), \(\Phi_{d}\) is
strictly increasing in \(s\) on \(\lbrack 0,1\rbrack\) and strictly
increasing in \(d\) at positive \(s\). The latter derivative has the
sign of \(s + x - 1\). At \(D\) the iterates are constant
\(s_{j} = \sigma\), \(t_{j} = u\). For \(d < D\) the costs decrease
strictly with \(j\), remaining positive. The \(t_{j}\) increase strictly
with \(j\) and decrease strictly with \(d\).

At \(d = d_{-}\) one already has \(t_{0} = z\). Whenever
\(t_{j - 1} = z\), (14) gives
\[t_{j} = \frac{2 - a - a(1 + x)/(z - x)}{d} + \frac{a(1 + z)}{z - x} - 1.\]
Substituting \(D\) for \(d\) gives \(t_{j} - z \geq 801/30820\) in I and
\(\geq 16781/26182\) in II. Both exceed \(1/40\). Consequently for every
\(n \geq 1\) the ratio \(t_{n}\) traverses \(\lbrack z,z + 1/40\rbrack\)
as \(d\) decreases, with \(t_{n - 1} < z\) throughout.

\subsection*{An exact dimension criterion}

Fix \(n \geq 1\), \(d \in \left( d_{-},D \right)\) with
\(z < t_{n} \leq z + 1/40\). Put
\[R = 1 + \frac{t_{n} - 1}{s_{n}},\quad c = \frac{t_{n} - z}{R},\quad q = \frac{g}{c}\text{ . }\quad(16)\]
\par\medskip\noindent\textbf{Lemma 7.} If \(P_{n} \leq q \leq \ell P_{n}\) and
\(q < RP_{n}\), then the prescribed set is nonempty with dimension
exactly \(d\).

\par\medskip\noindent\textbf{Construction.} For \(T\) between the last ratio of the descent
and \(W\) we have \(L_{x}(T) \leq L_{y}(T)\), by direct substitution.
The lower endpoint is below \(u\). Since \(s_{n} < 1\) and
\(s_{n + 1} < s_{n}\), we have
\(t_{n} < R < L_{x}\left( t_{n} \right)\). Also \(c \leq g\) and
\(L_{z}(W) \geq L_{y}(W) \geq L_{x}(W)\).

After the descent use the \(n\) steps \(\left( t_{j},\ell_{j} \right)\)
for \(0 \leq j < n\). They have rate \(d\) and preserve the requirements
at \(x,y\). The old height at \(z\) decays to
\(g/P_{n} \in \lbrack c,cR)\). The step \(\left( t_{n},R \right)\) now
gives height exactly \(c\) at \(z\) and preserves both other floors. It
fixes the cost at \(s_{n}\).

Return slowly from \(t_{n}\) to \(W\) with total ratio
\(\min(L_{x},L_{y},L_{z})\) as in §5. Indeed at \(t_{n}\) we have
\(h_{z}\left( t_{n} \right) = s_{n} = 2 - d\left( 1 + t_{n} \right)\)
and \(h_{x},h_{y}\) are smaller since
\(R < L_{x}\left( t_{n} \right) \leq L_{y}\left( t_{n} \right)\). At
\(W\) the maximum is \(h_{\ast}\) with rate greater than \(d\).
Concavity supplies the inequalities between the endpoints. Repeating
with increasing accuracy proves the lower bound.

\par\medskip\noindent\textbf{Converse.} Assume a strictly larger lower rate. At late \(z\)
records the cost is at most \(s_{n} + o(1)\) by the drift proof of (12),
since \(t_{n} - z = cR > ct_{n}\) and \(2 - h_{z}(T) - d(1 + T)\)
vanishes at \(t_{n}\) and is positive at \(W\). At a limiting visit to
\(b\) let \(Q\) be the start of the first \(z\) record at or after the
visit. Then \(Q \leq q\) since the old height at \(z\) is at most \(g\).
Thus only boundedly many first-argument jumps intervene. Pass to a
subsequence with a fixed number \(m\) of jumps and limiting ratios and
costs.

We have \(w_{0} \geq \sigma\), \(w_{m} \leq s_{n}\). The strict form of
(15) and monotonicity of \(\Phi_{d}\) exclude \(m \leq n\). For
\(m > n\) work backwards from \(w_{m} \leq s_{n}\) to obtain
\(w_{m - j} < s_{n - j}\) for \(1 \leq j \leq n\).

From (15) the product of the \(m\) multipliers satisfies
\[Q \geq \frac{w_{0} + x - 1}{w_{m} - a}\prod_{i = 1}^{m - 1}\frac{w_{i} + x - 1}{w_{i} - a} > \frac{\sigma + x - 1}{s_{n} - a}\prod_{i = 0}^{n - 1}\frac{s_{i} + x - 1}{s_{i} - a} = \ell P_{n}\text{ . }\quad(17)\]
Indeed each middle factor decreases with the cost and is greater than
one, and \((\sigma + x - 1)/(\sigma - a) = \ell\). This contradicts
\(Q \leq q\). Lemma 3 proves the upper bound. \hfill\(\square\)

\section{\texorpdfstring{8. Algebraic degrees at fixed \(a_{1}\) and
\(a_{2}\)}{8. Algebraic degrees at fixed a\_\{1\} and a\_\{2\}}}

In I, (16) gives \(R < 3\) on the stated range by
\(s_{n} = 2 - d\left( 1 + t_{n} \right)\) and \(d < D\). As \(t_{n}\)
goes from \(z\) to \(z + 1/40\), \(cP_{n}\) goes continuously from zero
to a value greater than \(g = 1/60\), since \(P_{n} \geq 2^{n}\). Choose
an open interval of \(d\) with \(2g/3 < cP_{n} < g\). Then
\(P_{n} < q < 3P_{n}/2\) and Lemma 7 applies.

Set \(Y = d/\left( a(1 - d) \right)\). The cost recursion (14) is
represented by \[\begin{pmatrix}
A_{j + 1} \\
B_{j + 1}
\end{pmatrix} = \begin{pmatrix}
 - 1 & 2 \\
 - \frac{1}{a} - Y & \frac{2}{a} - (x - 1)Y
\end{pmatrix}\begin{pmatrix}
A_{j} \\
B_{j}
\end{pmatrix},\quad\left( A_{0},B_{0} \right) = (\sigma,1).\] Here and
below a two-entry column denotes a vector. Then \(s_{j} = A_{j}/B_{j}\).
Write \(A = A_{n}\), \(B = B_{n}\), \(C = 2B - A\). We have
\[t_{n} + 1 = \frac{(1 + aY)C}{aYB},\quad R = \frac{C}{aYA},\quad c = \frac{A\left\lbrack (1 + aY)C - (1 + z)aYB \right\rbrack}{BC}\text{ . }\quad(18)\]
The matrix has determinant \((1 + x)Y\). At \(Y = 0\), \(s_{j} = a\) for
\(j \geq 1\) with \(B_{j} \neq 0\). Thus \(A,B\) are coprime. No root of
\(C\) cancels since \(C(0) \neq 0\). A root of \(B\) could cancel only
at \(- 1/a\), where \(B_{n} = \left( (1 + x)/a \right)^{n} \neq 0\).

In I the components satisfy \(V_{j + 2} = 3V_{j + 1} - 2YV_{j}\). For
\(m \geq 0\) both \(A_{2m}\) and \(B_{2m}\) have degree \(m\), with
leading coefficients
\[( - 2)^{m}\left( \sigma,e_{m} \right),\quad e_{m} = 1 + 3m\frac{\sigma}{2}.\]
Indeed \(A_{2m + 1} = 2B_{2m} - A_{2m}\) has degree \(m\) with leading
coefficient \(( - 2)^{m}\left( 2e_{m} - \sigma \right)\). The leading
term of \(B_{2m + 1}\) is \(( - 2)^{m}( - \sigma)Y^{m + 1}\). The
recurrence then gives the displayed even coefficients with
\(e_{m + 1} = e_{m} + 3\sigma/2\).

For even \(n = 2m\), the numerator of (18) has degree \(n + 1\) because
\((1 - z)e_{m} - \sigma \neq 0\), while the denominator has degree
\(n\). For odd \(n = 2m + 1\) the denominator has degree \(n + 1\) and
the numerator no larger degree. In either case the rational map has
degree \(n + 1\).

Write it as \(U/V\). Then \(U(Y) - TV(Y)\) is irreducible over
\(\mathbb{Q}(T)\) by coprimality and linearity in \(T\). Choose a
rational \(c_{0}\) in the interior of the image of the chosen interval
in (16). This interior exists by continuity and nonconstancy. Substitute
\(T = c_{0} + 1/k\) over the rational function field. Hilbert
irreducibility
\href{https://arxiv.org/pdf/1602.00314v1\#page=2}{{[}3{]}} gives
arbitrarily large integer specialisations of \(k\) preserving
irreducibility and degree. The corresponding \(Y\) and \(d\) have degree
\(n + 1\). Since \(c_{0}\) can lie in any open subinterval of the image,
these \(c\) are dense there. For degree one use the images of rational
\(d\) in the original interval under the continuous map (18). \hfill\(\square\)

\section{\texorpdfstring{9. Dimension formula for
\(b_{\xi}(6) = N\)}{9. Dimension formula for b\_\{\textbackslash xi\}(6) = N}}

Use family II for every real \(N \geq 66822\). Thus \(c = 36/(N - 6)\)
and \(q = g/c = (N - 6)/8352 \geq 8\). We determine \(d_{N}\) by two
formulas that agree at each transition.

For \(d \in \left\lbrack d_{-},D \right\rbrack\) let \(\tau\) be the
first \(T \geq 5/(1 - c)\) with \(2 - h_{z}(T) \geq d(1 + T)\). Put
\[K = h_{z}(\tau) = 2 - d(1 + \tau),\quad R = \frac{\tau - 5}{c} = 1 + \frac{\tau - 1}{K}.\]
We have \(5/(1 - c) < \tau < 201/40\). At the lower endpoint
\(h_{z} = 1\) and \(6d_{\rightarrow}1\). At the upper endpoint
\(L_{z} \geq 8\) since \(c \leq 1/320\), so \(h_{z} < 0.58\). The
inequality is also strict at six. Strict concavity gives the unique
first crossing. It increases strictly with \(d\) and \(c\), so \(K\)
decreases strictly in both. As \(7/10 < K < 1\), we have
\[\tau < R < 8 \leq L_{x}(\tau) < L_{y}(\tau).\] At every late \(z\)
record the cost is at most \(K + o(1)\) for lower rate at least \(d\),
by (12).

For each \(n \geq 1\) there is a unique
\(\delta_{n} = \delta_{n}(c) \in \left( d_{-},D \right)\) with
\[s_{n}\left( \delta_{n} \right) = K\left( \delta_{n},c \right)\quad\text{ or equivalently }\quad t_{n}\left( \delta_{n} \right) = \tau(\delta_{n},c).\]
Indeed \(t_{n}(D) = u < 5\) and
\(t_{n}\left( d_{-} \right) \geq t_{1}\left( d_{-} \right) > 201/40\) by
§7. The \(\delta_{n}\) increase strictly with \(n\). Write
\(P_{n} = P_{n}\left( \delta_{n} \right)\) for the product in (14)
evaluated here.

\subsection*{Bounds for the product \(P_{n}\)}

In II the ratios satisfy
\[t_{j + 1} = G_{d}\left( t_{j} \right),\quad G_{d}(t) = \frac{7}{4d} - \frac{3}{4}- \frac{(1/d - 1)}{t - 3}.\]
At \(D\) the two fixed points are \(u = 777/190\) and \(v = 4415/689\).
For \(t \geq u\), \(G_{d}(t) \geq G_{D}(t)\) whenever \(d \leq D\). At
\(d = \delta_{n}\) we have
\[v - t_{j + 1} \leq (u - 3)\frac{v - t_{j}}{t_{j} - 3},\quad\ell^{n} \leq P_{n} \leq \ell^{n}\frac{v - u}{v - 201/40} < 2\ell^{n}\text{ . }\quad(19)\]
The second comparison follows by multiplication, since
\(\ell = 4(u - 3)\). Also \(P_{1} < 8\) because \(t_{0} < 5\) at
\(\delta_{1}\). Choose the largest \(n\) with \(P_{n} \leq q\). Thus
\(P_{n} \leq q < P_{n + 1}\).

\subsection*{The two branches of \(d_{N}\)}

\par\medskip\noindent\textbf{Proposition 8.} If \(P_{n} \leq q \leq \ell P_{n}\), then
\(d_{N} = \delta_{n}\). If \(\ell P_{n} < q < P_{n + 1}\), then
\(d_{N}\) is the unique
\(d \in \left( \delta_{n},\delta_{n + 1} \right)\) satisfying
\(B_{n}(d,c) = q\), where \(B_{n}\) is given below.

The first assertion is Lemma 7 since \(R > 5 > \ell\). To define
\(B_{n}\) take
\(d \in \left\lbrack \delta_{n},\delta_{n + 1} \right\rbrack\) and work
backwards from \(u_{n + 1} = K(d,c)\). Set
\[u_{i} = \Phi_{d}^{- 1}\left( u_{i + 1} \right)\quad(i = n,\ldots,1),\quad u_{0} = \sigma,\]
\[B_{n}(d,c) = \frac{\sigma + 2}{K - a}\prod_{i = 1}^{n}\frac{u_{i} + 2}{u_{i} - a}\text{ . }\quad(20)\]
At \(\delta_{n}\) the entries \(u_{1},\ldots,u_{n + 1}\) are
\(s_{0},\ldots,s_{n}\) evaluated at \(\delta_{n}\). At
\(\delta_{n + 1}\) they are \(s_{1},\ldots,s_{n + 1}\) at that point.
The inverses exist and decrease continuously and strictly in \(d\).
Indeed the target of each inverse decreases while \(\Phi_{d}\) increases
in both variables. At each intermediate \(d\) its values at the two
endpoint preimages straddle the desired output. Induct from \(K\).

In particular \(\Phi_{d}(\sigma) \leq u_{1} \leq \sigma\) by comparison
with the two endpoints. All \(u_{i} > a\) and the factors in (20)
increase with \(d\). Using \((\sigma + 2)/(\sigma - a) = \ell\) gives
\[B_{n}\left( \delta_{n},c \right) = \ell P_{n},\quad B_{n}\left( \delta_{n + 1},c \right) = P_{n + 1}.\]
Thus \(P_{n + 1} > \ell P_{n}\) and the equation in the second case has
a unique solution.

\par\medskip\noindent\textbf{Jump sequence for the second branch.} After the same descent use
\(n + 1\) jumps with total multipliers and jump ratios
\[l_{i} = \frac{u_{i} + 2}{u_{i + 1} - a},\quad T_{i} = 3 + al_{i}\quad(0 \leq i \leq n).\]
Then \(\prod_{i}l_{i} = B_{n} = q\). The incoming and outgoing costs at
step \(i\) are \(u_{i},u_{i + 1}\). The bounds on \(u_{1}\) give
\(u \leq T_{0} \leq t_{0}(d)\), hence the first rate is at least \(d\).
All subsequent steps have \(T_{i} = \left( 2 - u_{i} \right)/d - 1\) and
rate exactly \(d\).

The ratios after the first increase since
\(\Phi_{d}\left( u_{1} \right) \leq \Phi_{d}(\sigma) \leq u_{1}\) with
at least one strict inequality. Strict decrease of the costs then
propagates. The ratio following \(T_{n}\) in (14) would be \(\tau\). As
\(G_{d}\) is increasing and \(G_{d}(5) > 201/40\), this gives
\(T_{n} < 5\). Thus all ratios are in \(\lbrack u,5)\) and the third
height decays to \(g/q = c\). Return through \((\tau,R)\) and then to
six exactly as in Lemma 7.

\par\medskip\noindent\textbf{Upper bound.} Assume a strictly larger lower rate. As in Lemma 7
take a limiting visit at \(y\) and continue to the first \(z\) record at
or after it. The costs satisfy \(w_{0} \geq \sigma > K \geq w_{m}\),
excluding \(m = 0\). By the strict form of (15), \(m \leq n\) is
impossible since \(s_{n}(d) \geq K\). If \(m \geq n + 1\), working
backwards gives \(w_{m - j} < u_{n + 1 - j}\) for \(1 \leq j \leq n\).
Consequently
\[q \geq Q\geq \frac{(\sigma + 2)}{K - a}\prod_{i = 1}^{m - 1}\frac{w_{i} + 2}{w_{i} - a} > B_{n}(d,c) = q,\]
a contradiction. This proves Proposition 8. \hfill\(\square\)

\subsection*{Monotonicity and the criterion \(d_{N} \geq d\)}

As \(N\) increases, \(q\) increases and \(c\) decreases. Each
\(\delta_{n}(c)\) increases strictly since \(K\) increases at fixed
\(d\). Thus \(P_{n}\) decreases and each boundary occurs at most once.
In a second interval the inverse costs at fixed \(d\) increase and
\(B_{n}\) decreases. The solution therefore increases strictly. If the
old \(d\) is below the new \(\delta_{n}\) compare directly with this
lower bound. Adjacent formulas agree at the endpoints and only finitely
many boundaries occur on a bounded interval by (19). Thus \(d_{N}\) is
continuous and strictly increasing.

For \(d_{-} < d < D\) find the first \(m \geq 1\) with
\(s_{m}(d) \leq K(d,c)\), up to
\(1 + \left\lfloor {\log q/\log 4} \right\rfloor\). If none exists
reject \(d_{N} \geq d\) by (19) and \(d_{N} \leq \delta_{n + 1}\). For
\(m = 1\) accept. For \(m > 1\) accept precisely if
\(B_{m - 1}(d,c) \leq q\). Indeed \(\delta_{m - 1} < d \leq \delta_{m}\)
and the two endpoint values of (20) give exactly this comparison.
Section 10 expresses it by matrix powers and a single quadratic root.

\subsection*{Asymptotic bounds for \(D - d_{N}\)}

Put \(H_{0}(t) = (t - u)/(v - t)\) and \(\rho = (v - 3)/(u - 3) > 1\).
We have
\[H_{0}\left( G_{D}(t) \right) = \rho H_{0}(t),\quad H_{0}\left( t_{n} \right) \geq \rho^{n}H_{0}\left( t_{0} \right)\quad\left( d = \delta_{n} \right).\]
Indeed \(G_{d} \geq G_{D}\) on this orbit and \(H_{0}\) increases there.
The left side of the inequality stays bounded and
\(t_{0} - u = (2 - \sigma)(1/d - 1/D)\). Thus
\(0 < D - d = O\left( \rho^{- n} \right)\) uniformly.

Let \(u_{d} < v_{d}\) be the fixed points of \(G_{d}\) near \(u,v\) for
\(d\) close to \(D\). They are smooth since the fixed points are
distinct. Write
\(\rho_{d} = \left( v_{d} - 3 \right)/\left( u_{d} - 3 \right)\). At
\(d = \delta_{n}\) the same fractional linear identity is now exact,
\[\frac{t_{n} - u_{d}}{v_{d} - t_{n}} = \rho_{d}^{n}\frac{t_{0} - u_{d}}{v_{d} - t_{0}}\text{ . }\quad(21)\]
The left side is bounded above and below away from zero since
\(5 < t_{n} < 201/40\). Moreover \(\rho_{d}^{n}/\rho^{n} \rightarrow 1\)
uniformly by the upper bound just proved. Since
\(\left| {t_{0} - u_{d}} \right| \ll D - d\), we obtain
\(D - d \asymp \rho^{- n}\). This applies to both \(\delta_{n}\) and
\(\delta_{n + 1}\) with the same \(c\). Now (19) and Proposition 8 give
\[D - d_{N} \asymp N^{- \gamma},\quad n = \frac{\log N}{\log\ell} + O(1).\]

\subsection*{Transition points between branches}

For \(1 \leq \lambda \leq \ell\) and \(n \geq 2\) write
\(N_{n}(\lambda)\) for the solution of \(q = \lambda P_{n}\). It is
unique. At \(N = 66822\) we have \(q = 8 < \ell^{n} \leq P_{n}\). As
\(N\) increases, \(q\) tends to infinity while \(P_{n}\) decreases
continuously. Put \(l_{n} = N_{n}(1)\) and \(r_{n} = N_{n}(\ell)\). The
two intervals are \(\left\lbrack l_{n},r_{n} \right\rbrack\) and
\(\left( r_{n},l_{n + 1} \right)\).

Fix \(\lambda\) and take \(N = N_{n}(\lambda)\),
\(d = d_{N} = \delta_{n}\). Here \(c \asymp \ell^{- n}\) by (19) and
\(t_{n} = \tau = 5 + O(c)\). Denote the derivatives of \(u_{d},v_{d}\)
at \(D\) by \(u',v'\). Differentiating the fixed point equation gives
\[u' = \frac{(7/4)(u - 3) - 1}{D^{2}(v - u)} > 0,\quad v' = - \frac{7}{4D^{2}} - u'.\]
Set
\[p = \frac{2 - \sigma}{D^{2}},\quad L_{0} = \frac{v - u}{v - 5},\quad\kappa = \frac{(5 - u)L_{0}}{p + u'}.\]
Since \(t_{0} - u_{d} = (p + u')(D - d) + O\left( (D - d)^{2} \right)\)
and \(\rho_{d}^{n}/\rho^{n} = 1 + O\left( n\rho^{- n} \right)\),
substitution in (21) yields
\[D - d = \kappa\rho^{- n} + O\left( n\rho^{- 2n} \right).\] Here
\(c = o\left( \rho^{- n} \right)\) since \(\ell > \rho\). Multiplying
the identities
\[\left( t_{j} - 3 \right)\left( v_{d} - t_{j + 1} \right) = \left( u_{d} - 3 \right)\left( v_{d} - t_{j} \right)\]
gives
\(P_{n}\left( v_{d} - \tau \right) = \left\lbrack 4\left( u_{d} - 3 \right) \right\rbrack^{n}\left( v_{d} - t_{0} \right)\).
To retain the constant term in \(N\), write
\(q\left( v_{d} - 5 \right) = \lambda P_{n}\left( v_{d} - \tau \right) + q(\tau - 5)\).
As \(qc = 1/232\) and \(\tau - 5 = cR\), this gives
\[N_{n}(\lambda) = 6 + 8352\lambda\left\lbrack 4\left( u_{d} - 3 \right) \right\rbrack^{n}\frac{v_{d} - t_{0}}{v_{d} - 5} + \frac{36R}{v_{d} - 5}.\]

\subsection*{Interval lengths and counts of integer parameters}

Put \(\beta = u'\kappa/(u - 3) > 0\) and
\(J = \kappa(\left( L_{0} - 1 \right)v' - p)/(v - 5)\). Using
\((1 + x)^{n} = 1 + nx + O\left( n^{2}x^{2} \right)\) for
\(n|x| \rightarrow 0\), we obtain
\[\left( 4\frac{u_{d} - 3}{\ell} \right)^{n} = 1 - \beta n\rho^{- n} + O\left( n^{2}\rho^{- 2n} \right),\quad\frac{v_{d} - t_{0}}{v_{d} - 5} = L_{0} + J\rho^{- n} + O\left( n\rho^{- 2n} \right).\]
Since \(\ell < \rho^{2}\) and \(R \rightarrow 1 + 4/(2 - 6D)\), it
follows that
\[N_{n}(\lambda) = 8352\lambda\left\lbrack L_{0}\ell^{n} + (\ell/\rho)^{n}\left( J - L_{0}\beta n \right) \right\rbrack + \Omega + o(1),\]
where \(\Omega = 6 + 36\left( 1 + 4/(2 - 6D) \right)/(v - 5)\) is
independent of \(\lambda\). The first interval has length asymptotic to
\(8352L_{0}(\ell - 1)\ell^{n}\). For the second interval, subtraction at
successive indices cancels \(\Omega\) and gives
\[l_{n + 1} - r_{n} = C(\ell/\rho)^{n}\left( n + \frac{23402282949}{9391107671} \right) + o(1),\quad C = 8352\ell L_{0}\beta(1 - 1/\rho).\]
The fraction is \(- 1/(\rho - 1) - J/\left( L_{0}\beta \right)\). The
number of integers strictly between \(r_{n}\) and \(l_{n + 1}\) differs
from the length by at most one.

Let \(T(Y)\) count the integers up to \(Y\) in the second intervals. For
\(l_{n} \leq Y < l_{n + 1}\), count just the preceding transition for a
lower bound and sum through the current transition for an upper bound.
Since \(\ell/\rho > 1\) and \(Y \asymp \ell^{n}\), this gives
\[T(Y) \asymp n(\ell/\rho)^{n} \asymp Y^{1 - \gamma}\log Y.\] Thus the
second intervals have density zero although their lengths tend to
infinity.

\par\medskip\noindent\textbf{Corollary.} The set of subsequential limits of
\(F(N) = N^{\gamma}\left( D - d_{N} \right)\) over integers \(N\) is
\[\lbrack M,\rho M\rbrack,\quad M = \kappa\left( 8352L_{0} \right)^{\gamma}.\]
The endpoints are approximately \(73.772292\) and \(230.757275\).

\par\medskip\noindent\textbf{Proof.} Write \(G(x) = D - d_{x}\). For \(a \leq x \leq b\)
monotonicity gives \[a^{\gamma}G(b) \leq F(x) \leq b^{\gamma}G(a).\]
Take \(\lbrack a,b\rbrack = \left\lbrack l_{n},r_{n} \right\rbrack\) and
then \(\left\lbrack r_{n},l_{n + 1} \right\rbrack\). We have
\(l_{n}/\ell^{n} \rightarrow 8352L_{0}\) and
\(r_{n}/\ell^{n} \rightarrow 8352\ell L_{0}\). Also
\(\rho^{n}G\left( l_{n} \right)\) and \(\rho^{n}G\left( r_{n} \right)\)
both tend to \(\kappa\). Since \(\ell^{\gamma} = \rho\), the bounds tend
to \(M\) and \(\rho M\), respectively, on both intervals.

For each fixed \(\lambda \in \lbrack 1,\ell\rbrack\) choose the integer
\[m_{n} = \min\left\{ \left\lfloor r_{n} \right\rfloor,\left\lceil {N_{n}(\lambda)} \right\rceil \right\}.\]
Eventually \(m_{n} \in \left\lbrack l_{n},r_{n} \right\rbrack\) and
\(\left| {m_{n} - N_{n}(\lambda)} \right| \leq 1\) since
\(r_{n} - l_{n} \rightarrow \infty\). Discarding a finite prefix, the
sequence increases strictly and
\(m_{n}/\ell^{n} \rightarrow 8352\lambda L_{0}\). Squeezing
\(G\left( m_{n} \right)\) between its endpoint values gives
\(F\left( m_{n} \right) \rightarrow M\lambda^{\gamma}\). As \(\lambda\)
varies, these limits fill the stated interval. \hfill\(\square\)

\section{\texorpdfstring{10. Bounds on the algebraic degree of
\(d_{N}\)}{10. Bounds on the algebraic degree of d\_\{N\}}}

Assume \(N\) integral. Use the two changes of variable
\[X = d/(1 - d),\quad Z = 7 - 8X,\quad L = \begin{pmatrix}
 - 1 & 2 \\
(Z - 15)/2 & Z + 1
\end{pmatrix},\quad\mathcal{D} = 14 - 2Z = \det L.\] Both changes
preserve degree. Write \(H = 232(\sigma + 2) = 7452/11\). The equality
\(\tau - 5 = cR\) gives in both cases
\[(1 + X)K^{2} - (2 - 4X + c)K + 2c = 0\text{ . }\quad(22)\] Indeed
\((\tau - 5)K = c(1 - d)(\tau + 1)\) and \(\tau + 1 = (2 - K)/d\). The
root \(K > 7/10\) is the larger one, since \(c \leq 1/320\).

In the first interval of Proposition 8 the matrix \(L\) acts on the cost
by the fractional linear transformation \(\Phi_{d}\) from (14). Thus at
\(d_{N}\) we have \[L^{n}\begin{pmatrix}
587 \\
638
\end{pmatrix} = \begin{pmatrix}
E \\
J/2
\end{pmatrix},\quad KJ = 2E\text{ . }\quad(23)\] Here \(E,J\) denote
polynomial entries. For the second interval put \(M = L/X\). In the
notation of (20), for \(i = 1,\ldots,n\), \[M\begin{pmatrix}
u_{i} \\
1
\end{pmatrix} = l_{i}\begin{pmatrix}
u_{i + 1} \\
1
\end{pmatrix},\quad(1, - a)M^{- n}\begin{pmatrix}
K \\
1
\end{pmatrix} = \frac{\sigma + 2}{B_{n}(d,c)}.\] The last equality uses
\(l_{0} = (\sigma + 2)/\left( u_{1} - a \right)\) and holds throughout
the interval of inversion. Since \(M^{- 1} = \operatorname{adj}(L)/16\)
and \(B_{n} = q = 1/(232c)\) at \(d_{N}\), here we set
\[(4, - 1){\operatorname{adj}(L)}^{n} = \left( J/2,4 \cdot 16^{n}Hc - E \right),\quad KJ = 2E\text{ . }\quad(24)\]
For either choice of \(E,J\), eliminating \(K\) gives the polynomial
\[P(Z,c) = (15 - Z)E^{2} - 2(Z - 3 + 2c)EJ + 4cJ^{2}\text{ . }\quad(25)\]
Conversely, at any root with \(Z \neq 15\) choose \(K = 2E/J\) if
\(J \neq 0\). If \(J = 0\) then \(E = 0\) so either root of (22) works.
This observation will let us bound the heights of roots that need not
correspond to a valid construction.

\subsection*{Coefficients of the two polynomials}

Set \(U_{0} = 0\), \(U_{1} = 1\) and
\(U_{i + 1} = ZU_{i} - \mathcal{D}U_{i - 1}\). By the characteristic
equation, \[L^{n} = U_{n}L - \mathcal{D}U_{n - 1}I\] and likewise for
its adjugate. In (23) we get
\[E = 689U_{n} - 587\mathcal{D}U_{n - 1},\quad J = (1863Z - 7529)U_{n} - 1276\mathcal{D}U_{n - 1}.\]
In (24) we get
\[E = 4 \cdot 16^{n}Hc + 7U_{n} - \mathcal{D}U_{n - 1},\quad J = (9Z - 7)U_{n} - 8\mathcal{D}U_{n - 1}.\]
For \(n \geq 2\) the degrees of \(E,J\) in \(Z\) are \(n - 1,n\), with
leading coefficients both equal to \(g = 1863\) or both equal to
\(g = 9\). The leading term of (25) is \((4c - 2)g^{2}Z^{2n}\) and
\(c \neq 1/2\). At \(n = 1\) substitution gives a nonzero polynomial of
degree at most two in either case. This proves \(e_{N} \leq 2n\).

\par\medskip\noindent\textbf{No fixed root.} For fixed \(Z \in \mathbb{C}\) there are at most
two \(c\) for each formula and each \(n \geq 2\). It suffices to exclude
a polynomial identity in \(c\). If \(J = 0\) with \(Z \neq 15\), \(E\)
cannot vanish identically. In (23) use invertibility for \(Z \neq 7\)
and evaluate at seven otherwise. In (24) use the nonzero coefficient of
\(c\). When \(J \neq 0\) an identity would make
\[(Z - 3 + 2c)^{2} - 4c(15 - Z)\] a polynomial square in \(c\) by
completing the square in \(E/J\). Its discriminant in \(c\) is
\(48(15 - Z)(7 - Z)\), forcing seven or fifteen. At seven
\(E(Z,0)/J = 1/8\) in either formula, so \(P(7,0) \neq 0\). At fifteen
both \(E(Z,0)\) and \(J\) are positive since \(\mathcal{D} = - 16\) and
the recurrence has positive terms. Thus \(P(15,0) \neq 0\) as well.

\subsection*{Logarithmic height estimates}

Use the absolute logarithmic height \(h(\alpha)\). In a containing
number field \(K'\) of degree \(b\) this is the sum of
\(\log\max(1,|\alpha|_{\nu})\) over the places, weighted by the local
degrees divided by \(b\). Absolute values extend those of
\(\mathbb{Q}\). We use the product formula, in particular
\(h(1/\alpha) = h(\alpha)\) for \(\alpha \neq 0\). Projective height
uses the local maximum over all coordinates. A quadratic root has height
at most the projective height of the coefficients plus \(\log 2\), by
the local root bound after division by the leading coefficient.

\par\medskip\noindent\textbf{Lemma 9.} All roots of (25) have bounded absolute height
independently of \(n,N\) in the two ranges.

\par\medskip\noindent\textbf{Proof.} Write \(v = (587,638)^{t}\). Omit the finite set
consisting of \(7,15\), roots of \(Z^{2} + 8Z - 56\) and roots of
\(\det(v,Lv) = 0\). The latter determinant is a nonconstant linear
polynomial. At any remaining root take \(K\) as specified after (25).
The distinct eigenvalues \(\lambda,\nu\) of \(L\) satisfy
\[\lambda + \nu = Z,\quad\lambda\nu = 14 - 2Z,\quad(\lambda + 2)(\nu + 2) = 18.\]
Their heights and that of \(K\) are \(O\left( 1 + h(Z) + h(c) \right)\)
by the quadratic equations. Apply the spectral projections
\((L - \nu I)/(\lambda - \nu)\) and \((L - \lambda I)/(\nu - \lambda)\)
to the appropriate one of
\[(1, - K)L^{n}v = 0,\quad(4, - 1){\operatorname{adj}(L)}^{n}\begin{pmatrix}
K \\
1
\end{pmatrix} = 4 \cdot 16^{n}Hc.\] The adjugate swaps the eigenvalues
on the two spaces. Thus
\[A\lambda^{n} + B\nu^{n} = R,\quad h(A) + h(B) \ll 1 + h(Z) + h(c).\]
The height estimate follows from the fixed number of field operations,
using the local triangle inequality and product formula. At least one
coefficient is nonzero. The second equation has nonzero right side and
in the first \((1, - K)\) cannot annihilate both \(v\) and \(Lv\). Label
so \(A \neq 0\).

At every place \(w\) at least one of \(|\lambda|_{w},|\nu|_{w}\) is at
most \(a_{w}\), with \(a_{w} = 1\) at finite places and seven at
infinite places, by the product 18 above. If \(|\lambda|_{w} > a_{w}\)
solve for \(\lambda^{n}\). In either case
\[{\max(1,|\lambda|_{w})}^{n} \leq 2^{\varepsilon_{w}}a_{w}^{n}\max(1,\left| A^{- 1} \right|_{w})\max(1,|B|_{w})\max(1,|R|_{w}),\]
where \(\varepsilon_{w}\) is one at infinite places and zero elsewhere.
Since \(h(R) = O\left( n + h(c) \right)\), summation gives
\[nh(\lambda) \ll n + h(Z) + h(c),\quad h(Z) \leq 2h(\lambda) + O(1).\]
The second bound follows from
\(Z = \left( \lambda^{2} + 14 \right)/(\lambda + 2)\) by taking the
local maximum of numerator and denominator. Now \(h(c) = O(n)\) by (19).
Absorption gives \(h(Z) = O(1)\) for large \(n\), and bounded indices
have only finitely many inputs. \hfill\(\square\)

\subsection*{Separation from a rational limit}

Lemma 9 gives \(h\left( d_{N} - D \right) = O(1)\) since the change of
variable and translation are fixed rational operations. At the chosen
real embedding a nonzero algebraic number \(\beta\) of degree \(e\)
satisfies \(- \log|\beta| \leq eh(\beta)\) by applying the definition to
its reciprocal. Thus
\[n\log\rho - O(1) \leq - \log(D - d_{N}) \leq e_{N}h\left( d_{N} - D \right) \ll e_{N}.\]
Combined with \(e_{N} \leq 2n\) this gives the two-sided degree estimate
in Theorem 2.

\section{11. Sharpness at powers of two}

Suppose \(n = 2^{k}\) with \(k \geq 1\). We show that \(e_{N} = 2n\) for
\(v_{2}(N - 6) \in \left\{ 2,3,4 \right\}\), with at most a bounded
number of exceptions per interval, uniformly in \(n\). Here \(v_{2}\) is
the valuation at two normalised by \(v_{2}(2) = 1\). The condition
selects seven classes modulo 32.

By Lemma 9 the roots of degree at most two in (25) form a fixed finite
set over all these inputs. Indeed their conjugates have bounded height
as well, so the rational coefficients of their monic minimal polynomials
have bounded numerators and denominators. The no-fixed-root argument of
§10 therefore gives only \(O(1)\) integers in each interval with a
factor of degree at most two. It remains to find a factor of degree at
least \(2n - 2\).

\subsection*{A root with prescribed valuation}

Extend the valuation to an algebraic closure. Give \(Z\) weight
\(\theta = n/(2n - 2)\), so the weight of \(aZ^{i}\) is
\(v_{2}(a) + i\theta\). The unique lowest term of \(U_{n}\) is
\(Z^{n - 1}\) of weight \(n/2\). Indeed, treating \(\mathcal{D}\) as a
separate variable, the recurrence gives
\[U_{2m} = U_{m}\left( 2U_{m + 1} - ZU_{m} \right),\quad U_{n} \equiv Z^{n - 1}\quad\left( \operatorname{mod}2 \right).\]
For example the first identity follows by squaring \(L^{m}\) and
comparing the coefficient of \(L\) before substituting
\(\mathcal{D} = 14 - 2Z\). Each term with \(\mathcal{D}\)-exponent
\(1 \leq j \leq n/2 - 1\) therefore has weight after substitution at
least
\[1 + j + (n - 1 - 2j)\theta = 1 + \frac{n}{2} - \frac{j}{n - 1} > \frac{n}{2}.\]
In \(\mathcal{D}U_{n - 1}\) the term with determinant exponent \(j\) has
weight at least \(j + (n - 2j)\theta\). The minimum is at \(j = n/2\)
with coefficient \(\pm 1\) before substitution. This gives the unique
lowest term \(\pm 14^{\frac{n}{2}}\).

In either formula \(E\) now has lowest terms at degrees zero and
\(n - 1\), whereas \(J\) has just one at degree \(n - 1\), all of weight
\(n/2\). The extra term \(4 \cdot 16^{n}Hc\) in (24) has valuation at
least \(4n + 2\). If \(v_{2}(c) = 0\) or \(- 1\), only the first summand
of (25) contributes in weight \(n\). At \(v_{2}(c) = - 2\) all three
contribute, but the constant term survives and the coefficient at degree
\(2n - 2\) is odd, being a sum of three odd units in this weight.

Thus \(P(Z,c)\) has at least two lowest terms, at degrees zero and
\(2n - 2\). Some root \(Z\) has valuation \(\theta\). Otherwise every
linear factor in the splitting field would have a unique lowest term,
and so would the product. At this root \(J \neq 0\) by its unique lowest
term.

\subsection*{Degree of the irreducible factor containing \(Z\)}

Since \(\theta\) has reduced denominator \(n - 1\), the elements
\(1,Z,\ldots,Z^{n - 2}\) have distinct valuations modulo one. Set
\(A = 15 - Z\), \(B = Z - 3 + 2c\) and \(w = E/J\). By (25),
\[Aw^{2} - 2Bw + 4c = 0.\] For \(v_{2}(c) = - 1\), the number \(2c - 3\)
is even, so \(v_{2}(B) > 1/2\). Thus \((Aw - B)^{2} = B^{2} - 4cA\) has
valuation one. Multiplying the listed powers also by \(Aw - B\) gives
\(2(n - 1)\) elements in \(\mathbb{Q}(Z)\) with distinct valuations
modulo one, since \(n - 1\) is odd. They are linearly independent over
\(\mathbb{Q}\).

For \(v_{2}(c) = 0\), take \(Y = Aw/(2B)\). It satisfies
\(Y^{2} - Y + cA/B^{2} = 0\) with \(A,B\) units. For \(v_{2}(c) = - 2\)
take \(Y = w\) and divide its equation by \(A\). In either case the
equation is monic integral and reduces to
\[Y^{2} + Y + 1 = 0\quad\text{ over }\mathbb{F}_{2.}\] Thus \(Y\) is a
unit with residue outside \(\mathbb{F}_{2}\). The \(2(n - 1)\) elements
\(Z^{i},YZ^{i}\), \(0 \leq i \leq n - 2\), are again independent. At
each index, divide a nonzero pair of rational coefficients by the
smaller power of two in them. Reduction shows that the two terms cannot
cancel to higher valuation. Different indices give distinct fractional
valuations.

This gives a rational irreducible factor of degree at least \(2n - 2\).
Outside the bounded exceptional set found above, there is no proper
complementary factor. Consequently \(P\) is irreducible and
\(e_{N} = 2n\).

For instance, take \(s\) consecutive integers in the window
\(2\ell^{n} < q \leq 3\ell^{n}\). By (19) all lie in the first interval.
Every block of 32 meets all seven classes, so at least
\(7\left\lfloor {s/32} \right\rfloor - B\) of the integers have degree
\(2n\), with \(B\) independent of \(k\) and \(s\). Since these windows
grow without bound, \(n = \log N/\log\ell + O(1)\) and
\(e_{N} \leq 2n\), we obtain
\[\limsup\limits_{N \rightarrow \infty}\frac{e_{N}}{\log N} = \frac{2}{\log\ell}.\]
This proof of sharpness uses no uniform form of Hilbert irreducibility.

\subsection*{An arithmetic progression without exceptions}

\par\medskip\noindent\textbf{Proposition 10.} Let \(n = 2^{k}\), \(k \geq 1\), and let \(N\)
be an integer with \[2\ell^{n} < \frac{N - 6}{8352} \leq 3\ell^{n}.\] If
\(N \equiv 334\left( \operatorname{mod}880 \right)\), then
\(e_{N} = 2n\). For \(k\) outside the classes \(4,7,10\) modulo 12, it
suffices that \(N \equiv 14\left( \operatorname{mod}80 \right)\).

\par\medskip\noindent\textbf{Proof.} By (19), \(P_{n} < 2\ell^{n}\) and
\(\ell P_{n} \geq \ell^{n + 1} > 3\ell^{n}\), so (23) applies. Put
\(t = N - 6\). In both progressions
\(t \equiv 8\left( \operatorname{mod}16 \right)\), hence we have a
factor of degree at least \(2n - 2\). Clear denominators to obtain
\[P_{t} = t\left\lbrack (15 - Z)E^{2} - 2(Z - 3)EJ \right\rbrack + 144J(J - E),\quad\begin{pmatrix}
E \\
J
\end{pmatrix} = M^{n}\begin{pmatrix}
587 \\
1276
\end{pmatrix},\] where \(M = \begin{pmatrix}
 - 1 & 1 \\
Z - 15 & Z + 1
\end{pmatrix}\) is the matrix of (23) after doubling the second
coordinate. If \(P_{t}\) were reducible over \(\mathbb{Q}\), the large
irreducible factor would leave a factor of degree one or two. Gauss's
lemma gives such a factor over \(\mathbb{Z}\). The leading coefficient
\((144 - 2t)1863^{2}\) is nonzero modulo five at \(t \equiv 3\) and
modulo eleven at \(t \equiv 9\). Thus each reduction used below
preserves both factor degrees.

To reproduce the two finite calculations, write
\(M^{2^{k}} = u_{k}M + v_{k}I\). Start at
\(\left( u_{0},v_{0} \right) = (1,0)\) and square by
\[(u,v) \mapsto \left( u(Zu + 2v),v^{2} - (14 - 2Z)u^{2} \right).\] Both
progressions give \(t \equiv 3\left( \operatorname{mod}5 \right)\). Set
\(t = 3\) and take the 25 elements \(Z\) of
\(\mathbb{F}_{5}\lbrack w\rbrack/\left( w^{2} - 2 \right)\). For each,
the pair at 16 equals the pair at 4. For \(1 \leq k \leq 15\) the
complete list of zeros of \(P_{t}\) is
\[(k,Z) = (4,2 \pm 2w),\quad(7, \pm w),\quad(10,3 \pm 2w).\] This
excludes linear factors throughout and quadratic factors except in the
three indicated classes, since every quadratic splits in this field.

In the narrower progression we also have
\(t \equiv 9\left( \operatorname{mod}11 \right)\). For each
\(a,b \in \mathbb{F}_{11}\) reduce modulo \(Z^{2} - bZ - a\) and set
\(t = 9\). The pair at 64 equals the pair at 4, and \(P_{t}\) has
nonzero remainder for all
\[k = 4 + 12i + 3j,\quad 0 \leq i \leq 4,\quad 0 \leq j \leq 2.\] The
period 60 covers the three remaining classes. A quadratic divisor would
have zero remainder in the test for its monic associate. This includes
split and repeated factors. Thus \(P_{t}\) is irreducible, and the
change of variable in §10 gives \(e_{N} = 2n\). \hfill\(\square\)

The interval contains every
\(N = 334 + 880\left( \left\lceil {19\ell^{n}} \right\rceil + i \right)\)
with integer \(0 \leq i \leq 8\ell^{n}\). At \(n = 2\) this gives 152
dimensions of degree four, from \(N = 318014\) to \(N = 450894\) in
steps of 880.

The program \texttt{product\_progression.py} checks the finite
calculations by squaring \(L\) in (23) directly. Modulo eleven,
\(Z = 4\) is always a root. This explains why the calculation at five is
still needed.

\section{\texorpdfstring{12. Algebraic degree of \(d_{N}\) for almost
all \(N\)}{12. Algebraic degree of d\_\{N\} for almost all N}}

The following stronger estimate uses a separate input. Assume the
Riemann hypothesis for Dedekind zeta functions of number fields, as in
Tang, Wu and Xu
\href{https://hexagonmath.org/pdf/2612.02311v1\#page=2}{{[}11, Theorem
1.2{]}}. We obtain
\[\left| \left\{ N \in \mathbb{Z}:66822 \leq N \leq Y,e_{N} \neq 2n(N) \right\} \right| \ll \sqrt{Y}(\log Y)^{4}\text{ . }\quad(26)\]
Here the braces count integers and \(n(N)\) is the index selected by
(19). This proves the remaining assertion of Theorem 2.

\subsection*{Irreducibility over the parameter field}

Take \(n \geq 2\). Both polynomials (25) are irreducible in
\(\mathbb{C}(c)\lbrack Z\rbrack\). Neither has a factor depending only
on \(Z\), by the no-fixed-root calculation in §10. In case (23) the
degree in \(c\) is exactly one, which suffices.

In case (24) write
\[(A,B) = (1, - 1/4)\left\lbrack \frac{1}{16}\begin{pmatrix}
8 - 8X & - 2 \\
4 + 4X & - 1
\end{pmatrix} \right\rbrack^{n}.\] Over \(\mathbb{C}(X)\) substitute
\(Hc = AK + B\). This is an invertible affine change since \(A \neq 0\).
Up to a nonzero multiplier (25) becomes
\[\left\lbrack H(1 + X) - A \right\rbrack K^{2} + \left\lbrack 2A - B - H(2 - 4X) \right\rbrack K + 2B.\]
Its discriminant is \(R^{2} - 24HXB\), where \(R = 2A + B - H(2 - 4X)\).
The first power gives \(A_{1} = (7 - 9X)/16\), \(B_{1} = - 7/64\).
Multiplication by the matrix shows that for \(n \geq 2\) the degrees of
\(A,B\) are \(n,n - 1\) and the leading coefficient of \(A\) is four
times that of \(B\). Also
\[R(0) = \frac{7}{4}\left( \frac{7}{16} \right)^{n} - 2H < 0.\] If the
discriminant were a rational function square it would be a polynomial
square. Choose the sign of the square root to match the leading term of
\(R\). Since the difference of the squares has degree \(n = \deg R\),
the root must be \(R + k\) with \(k\) a nonzero constant. At zero this
gives \(k = - 2R(0) > 0\). But the leading coefficient in
\(2kR + k^{2} = - 24HXB\) gives \(k = - 3H/2\). This contradiction and
Gauss's lemma prove both assertions.

\subsection*{The uniform Hilbert estimate}

Substitute \(c = 36/m\) with \(m = N - 6\) and clear denominators in
(25). The resulting integral polynomial is irreducible in
\(\mathbb{Q}(m)\lbrack Z\rbrack\), of degree \(2n\) in \(Z\) and at most
two in \(m\). Its maximum absolute coefficient has logarithm \(O(n)\),
by the recurrence for \(U_{j}\). Indeed the sum of the absolute
coefficients grows at most by a factor 17 relative to the larger of the
two preceding sums. The remaining formulas use a fixed number of
products and factors at most exponential in \(n\).

For an integral polynomial of total degree \(d'\) and coefficient bound
\(H'\), irreducible over the rational function field, {[}11{]} bounds
failures through \(M\) positive integer parameters by
\[O\left( \sqrt{M}(d')^{2}\left( 2 + d' + \log(2H') + \log(2M) \right)\log(2M) \right).\]
This includes degree drops. The constant is absolute. At each index we
need the hypothesis only for number fields of degree at most \(2n + 2\).
This is a special case of the statement of
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{{[}8,
Theorem 1.1{]}}. We make the dependence explicit so that the earlier
results can be read independently of both recent papers.

Both intervals at index \(n\) lie below \(m < 16704\ell^{n + 1}\) by
(19). Thus the exception count there is
\(O\left( n^{4}\ell^{\frac{n}{2}} \right)\). Summing up to
\(n \leq \log(Y/8352)/\log\ell\) and including the finite \(n = 1\)
range proves (26). \hfill\(\square\)

\subsection*{Exact degrees for indices 1 through 5}

\par\medskip\noindent\textbf{Proposition 11.} Unconditionally, \(e_{N} = 2n\) for all
93,812,981 integers in the table except \(N = 152772\), where
\(d_{N} = 670397/3323309\) and \(e_{N} = 1\).

{\small 
\begin{longtable}[]{@{}lllll@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Index & First \(N\) & Second interval starts & Last \(N\) & Upper
degree \\
1 & 66,822 & 197,044 & 226,778 & 2 \\
2 & 226,779 & 987,917 & 1,069,105 & 4 \\
3 & 1,069,106 & 4,658,579 & 4,837,053 & 6 \\
4 & 4,837,054 & 21,078,834 & 21,412,541 & 8 \\
5 & 21,412,542 & 93,313,039 & 93,879,802 & 10 \\
\end{longtable}
}

For each boundary \(q = \lambda P_{j}\) of §9 with
\(\lambda \in \left\{ 1,\ell \right\}\) write \(c_{N} = 36/(N - 6)\) and
\(q_{N} = (N - 6)/8352\). For consecutive integers \(k,k + 1\) use a
rational \(d\) satisfying
\[\delta_{j}\left( c_{k} \right) < d < \delta_{j}\left( c_{k + 1} \right),\quad q_{k} < \lambda P_{j}(d) < q_{k + 1}.\]
Since \(P_{j}(d)\) decreases in \(d\), the boundary lies strictly
between these integers. The bounds on \(d\) follow because
\(t_{j} - 5 - c_{N}\left( 1 + \left( t_{j} - 1 \right)/s_{j} \right)\)
has signs \(- , +\) respectively at \(d\). Its only zero is
\(\delta_{j}\left( c_{N} \right)\). For \(k = 197043\) take \(j = 1\),
\(\lambda = \ell\) and \(d = 149729/742226\). All ten witnesses are in
\texttt{ExamplesTable.lean}.

For \(n = 1\) a rational root requires a square discriminant. Testing
the square residues of the two discriminants leaves only \(N = 152772\)
(\texttt{ExamplesSquares.lean}). Here (25) gives
\[357747567232d^{2} - 211842250217d + 28176115513 = 0.\] The roots are
\(670397/3323309\) and \(42029/107648\). Only the first is below \(D\).

\subsection*{Certificates for degrees four to ten}

For \(n \geq 2\) put \(r = 2n\) and \(m = N - 6\). Multiply (25) by
\(m\) for (23) and by \((11m)^{2}\) for (24). With \(Z = 7 - 8X\) the
result is \(8F(X)\) for \(F \in \mathbb{Z}\lbrack X\rbrack\). Each
certificate gives a prime \(p \equiv 1\operatorname{mod}r\) and
\(g \in \mathbb{F}_{p}\) with \(\zeta = g^{(p - 1)/r}\) of order \(r\).
Modulo \(p\), \(F\) is nonzero. For \(y^{r} = g\) the certificate gives
\(h \in \mathbb{F}_{p}\lbrack X\rbrack\) of degree below \(r\) with
nonzero linear coefficient and \(F\left( h(y) \right) = 0\).

Frobenius sends \(y\) to \(\zeta y\), so its orbit has size \(r\). The
values \(h\left( \zeta^{i}y \right)\) for \(0 \leq i < r\) are also
distinct. An equality would give a polynomial of degree below \(r\)
vanishing at \(y\), with nonzero linear coefficient. An integral factor
of \(F\) vanishing modulo \(p\) at \(h(y)\) therefore has at least \(r\)
distinct roots and is nonzero modulo \(p\). Gauss's lemma gives
irreducibility over \(\mathbb{Q}\), hence \(e_{N} = r\).

For example, \(N = 226779\) gives
\(F \equiv 4X^{4} + 2X^{3} + 2X^{2} + 3X + 3\operatorname{mod}5\). Take
\(y^{4} = 2\) and \(h(y) = 3 + y + 2y^{2}\). This works for every
\(N \equiv 4\operatorname{mod}5\) in the same interval. The 39,147
classes cover all eight intervals, as verified in
\texttt{SweepSummary.lean}. \hfill\(\square\)

Two further calculations with reductions of unchanged degree use gcds
with \(X^{p^{j}} - X\) for \(1 \leq j \leq n\), or injectivity of
Frobenius with a one-dimensional fixed space. Whether there are
infinitely many degree drops remains open.

Lean also verifies Figure 1 at all 61 sample points, Theorem 1, the
unconditional part of Theorem 2, the interval estimates and corollary in
§9, Lemma 9, the seven classes and Proposition 10. For (26) the portable
build assumes the uniform estimate in {[}11{]} and its zeta hypothesis.
The joint build supplies both proofs in \texttt{ProductBoth.lean}.

\subsection*{References}

{[}1{]} Y. Bugeaud and L. Liao.
\href{https://arxiv.org/pdf/1404.1889v3}{\emph{Uniform Diophantine
approximation related to \(b\)-ary and \(\beta\)-expansions.}}
arXiv:\allowbreak{}1404.1889v3 (2014).

{[}2{]} D. Campagnoli. \emph{Products of numbers with prescribed
irrationality exponents.} Companion manuscript, 29 December 2026,
Theorem 6.

{[}3{]} A. Castillo and R. Dietmann.
\href{https://arxiv.org/pdf/1602.00314v1}{\emph{On Hilbert's
irreducibility theorem.}} arXiv:\allowbreak{}1602.00314v1 (2016), Theorem 1 and
Corollary 2.

{[}4{]} T. Das, L. Fishman, D. Simmons and M. Urbański.
\href{https://arxiv.org/pdf/1901.06602v13}{\emph{A variational principle
in the parametric geometry of numbers.}} arXiv:\allowbreak{}1901.06602v13 (2023).

{[}5{]} L. Fang, C. G. Moreira and Y. Zhang.
\href{https://arxiv.org/pdf/2409.00521v1}{\emph{Fractal geometry of
continued fractions with large coefficients and dimension drop
problems.}} arXiv:\allowbreak{}2409.00521v1 (2024).

{[}6{]} O. N. German. \href{https://arxiv.org/pdf/2507.03554}{\emph{On
the weak uniform Diophantine exponent of a real number.}}
arXiv:\allowbreak{}2507.03554v1 (2025).

{[}7{]} N. Moshchevitin.
\href{https://arxiv.org/pdf/2603.25071v1}{\emph{Weak approximations,
Diophantine exponents and two-dimensional lattices.}} arXiv:\allowbreak{}2603.25071v1
(2026).

{[}8{]} OpenAI.
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{\emph{The
extended Riemann hypothesis for Dedekind zeta functions.}} 11 December
2026. See also \href{https://math.mit.edu/~drew/erh/}{A. V. Sutherland's
verification record}, 24 December 2026.

{[}9{]} M. Rivard-Cooke and D. Roy.
\href{https://arxiv.org/pdf/1912.06483v1}{\emph{Counter-examples in
parametric geometry of numbers.}} arXiv:\allowbreak{}1912.06483v1 (2019).

{[}10{]} J. Schleischitz.
\href{https://arxiv.org/pdf/2002.08228v5}{\emph{Metric results on
sumsets and Cartesian products of classes of Diophantine sets.}} Results
Math. 78 (2023), article 215. Numbering follows arXiv:\allowbreak{}2002.08228v5.

{[}11{]} Q. Tang, L. Wu and S. Xu.
\href{https://hexagonmath.org/pdf/2612.02311v1}{\emph{Uniform polynomial
bounds for Hilbert irreducibility under GRH.}} Hexagon 2612.02311v1, 15
December 2026. Daniel Campagnoli directed the project. AI agents
developed the mathematics and wrote the paper and Lean proofs.

\end{document}